\documentclass[10pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[letterpaper,margin=0.94in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{164967}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={A finite counterexample to Borsuk's conjecture in dimension 44},pdfauthor={Alexander Kolpakov}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Zh}{\widehat{\mathbb Z}}
\newcommand{\bfins}{b_{\mathrm{fin}}}

\newcommand{\eps}{\varepsilon}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,d}

\newcommand{\id}{\mathbf 1}

\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Ball}{\mathcal B}
\title{\bfseries A finite counterexample to Borsuk's conjecture\\ in dimension 44}
\author{Alexander Kolpakov}
\date{Version 3, 30 December 2026}
\begin{document}
\maketitle
\vspace{-1.4em}
\begin{abstract}
We count rational configurations of $m=10^{16\,000\,000}$ points in
dimension $44$ that require at least $46$ pieces of strictly smaller
diameter. Their diameter graphs contain no $K_{10,10}$. In an explicit
finite family of rational lines of height at most $10^{4\,000\,000}$,
more than a fraction $1-10^{-1000}$ of the ordered samples of $m$
distinct lines have both properties after taking rank-one projectors.
The dimension of an explicit quotient of a polynomial ring over
$\Q$ counts the unordered configurations. We prove the estimate using sixteen successive truncations,
a Fourier count of perpendicular pairs and a bound for rational points
on a bipartite incidence variety. More generally, in every order $n\ge7$
the infimum of the independence ratios of finite orthogonality graphs
on rational lines equals the measurable spherical independence ratio.
Lean~4 has checked formal proofs of all fifteen numbered results,
including the quantitative rational point count and the projective cap
bound, using only its standard axioms.
\end{abstract}

\section{The rational point count}\label{intro}

How many points suffice for a finite counterexample in dimension 44,
and how many configurations realize the obstruction? The first version
\cite{first} proved existence by a limiting argument. We now give a
finite family and count its successful configurations.

Let $Y$ be the eight-dimensional variety of rank-one orthogonal
projectors over $\Q$,
\[
 Y=\{P\in\operatorname{Mat}_9:P=P^{\mathsf T},\ P^2=P,\ \operatorname{tr}P=1\}.
\]
For $(P_1,\ldots,P_m)\in Y^m$ write $d_{ij}=\operatorname{tr}(P_i P_j)$.
Define the locally closed subvariety $\mathcal U_{m,k}\subseteq Y^m$ by
\begin{align}
 &\prod_{i<j}(1-d_{ij})\ne0,\label{distinct}\\
 &\prod_{\{i,j\}\subset S}d_{ij}=0
      && (S\subseteq [m],\ |S|=k),\label{indep}\\
 &\sum_{i\in S,\ j\in T}d_{ij}\ne0
      && (|S|=|T|=10,\ S\cap T=\varnothing).\label{nobip}
\end{align}
Here $S,T\subseteq[m]$ and the product in \eqref{indep} is over unordered
pairs of distinct indices. Set
\[
 N=10^{4\,000\,000},\qquad m=10^{16\,000\,000},\qquad k=\lceil m/45\rceil .
\]
For the set $\mathcal A$ of primitive vectors of length at most $N$
specified in Section~\ref{sieve}, let
$\mathcal P=\{P_x=xx^{\mathsf T}/(x\cdot x):x\in\mathcal A\}$.
Write $n=|\mathcal P|$ and $(n)_m=n(n-1)\cdots(n-m+1)$.

\begin{theorem}[Rational point count]\label{config}
We have $10^{35\,500\,000}<n<10^{36\,000\,000}$ and
\[
 \boxed{\quad
 (1-10^{-1000})(n)_m
 < \#\big(\mathcal U_{m,k}(\Q)\cap\mathcal P^m\big)
 \le (n)_m .\quad}
\]
Every counted point gives a set of $m$ rational points in dimension
44 requiring at least 46 parts of smaller diameter and having no
$K_{10,10}$ in its diameter graph. The full set $\mathcal P$ already
requires at least 46 parts.
\end{theorem}

\paragraph{Rational lines.}
The image line recovers $[x]$ from $P_x$. Indeed an idempotent of
trace one has rank one, and symmetry makes its image perpendicular
to its kernel. Thus $[x]\mapsto P_x$ identifies $Y$ with the complement
of $Q(x)=x\cdot x=0$ in $\mathbb P^8$, proving rationality and the
dimension assertion. Every rational line lies in this open set.
Its height is the length of a primitive integer representative.
The sieve selects at most one representative of each line.

On rational points $d_{ij}=(x_i\cdot x_j)^2/(Q(x_i)Q(x_j))$ lies
in $[0,1]$. The open conditions may be replaced by the single equation
$uD_*=1$ with $D_*$ the product of the quantities required to be
nonzero. The extra variable is then unique, so this does not change
the count. We need no rational parametrization of $\mathcal U_{m,k}$.

\paragraph{From configurations to partitions.}
For a finite set of positive diameter, join pairs at that distance.
A part has strictly smaller diameter exactly when it contains no
edge. Thus the minimum number of parts equals the chromatic number
of the diameter graph, even if a cover may overlap. Write $\bfins(d)$
for the largest such minimum in $\R^d$. It is finite by scaling to
diameter one and partitioning a containing unit cube into cubes of
side less than $1/\sqrt d$.

The squared Frobenius distance is $2-2d_{ij}$.
Equation \eqref{distinct} ensures distinctness and \eqref{indep}
forces every $k$-set to contain a pair at distance $\sqrt2$.
Thus each part of smaller diameter has at most $k-1$ points and
$45(k-1)<m$. Nonnegativity makes \eqref{nobip} exactly the required
exclusion. To obtain rational coordinates translate by $-I_9/9$,
reflect the diagonal in the hyperplane normal to $(-2,1,\ldots,1)$
and drop its now zero first entry. Replace consecutive pairs
$(a,b)$ of strict upper triangular entries by $(a+b,a-b)$.
The reflection takes the all-ones vector to $3e_1$, and
$(a+b)^2+(a-b)^2=2(a^2+b^2)$. These $8+36=44$ rational coordinates
therefore preserve all distances.

\paragraph{A finite algebra for the count.}
There is a second description which eliminates the ordering.
Index variables $z_i$ by the $n$ points of $\mathcal P$, put
$z_S=\prod_{i\in S}z_i$, and write $S\perp T$ for all cross inner
products vanishing. Define
\[
 A_k(z)=\sum_{\substack{|S|=k\\\text{no perpendicular pair in }S}}z_S,
 \qquad
 B_{10}(z)=\sum_{\substack{|S|=|T|=10\\ S\perp T}}z_Sz_T .
\]
In the second sum disjointness is automatic. Then the count in the
box equals $m!\dim_\Q \mathcal R$, where
\[
 \mathcal R=\Q[z_1,\ldots,z_n]\Big/
  \Big(z_i^2-z_i\ (1\le i\le n),\ \sum_i z_i-m,\ A_k,\ B_{10}\Big).
\]
Indeed the Boolean quotient splits as a product of copies of $\Q$
indexed by subsets. The other equations keep precisely the factors
indexed by valid subsets, since sums of nonnegative integers vanish
only termwise. Before imposing the last two equations the trace of
multiplication by $z_S$ on the size-$m$ layer is
$\binom{n-|S|}{m-|S|}$, taken as zero if $|S|>m$.
Thus the dimension can alternatively be computed as the trace of
the product of $1-z_F$ over all forbidden supports $F$. Each factor
is an idempotent. This provides an exact finite calculation for small
instances. For example, take the sixteen lines of squared height at most
two supported in the first four coordinates. Choose six lines, require
a perpendicular pair in each triple, and exclude $K_{2,2}$. The
algebra has dimension 108, giving 77,760 ordered points.
The script \texttt{pointvariety44.py} checks the trace against
direct enumeration of all $\binom{16}{6}=8008$ subsets.

The bipartite test has a shorter description. The spans of two
perpendicular families have dimensions summing to at most nine.
One therefore has dimension at most four. Enumerate subspaces $L$
spanned by at most four input lines and test whether both $L$ and
$L^\perp$ contain ten selected lines. This gives exactly the same
forbidden locus on Boolean points. The related variety of the two
families, allowing repeated lines, has eight rational components.
Section~\ref{sec:bipartite} counts its rational points with distinct entries.

Theorem~\ref{size} below gives a complementary lower bound.
Any proof using independent weight below $1/45$ on real lines
in nine-space requires more than $62$ trillion distinct lines.
This restriction concerns the certificate used in \eqref{indep}.
It does not bound the size needed for a proof by ordinary coloring.

\paragraph{Why finiteness matters.}
Kalai \cite[Problem 2.2]{K} asked whether finite and unrestricted
Borsuk numbers coincide. On an infinite set, a piece can have full
diameter even if no two of its points realize that distance.
For example, the nine-dimensional counterexample of OpenAI \cite{O}
uses the space of all lines in $\R^4$ with perpendicular pairs as
diameter pairs. For any \emph{finite} selection the graph of pairs
at that original diameter is eight-colorable. Choose coordinates in
which no representative has a zero entry, possible since each forbidden
condition excludes a null set of rotations. Orient each vector to have
positive first coordinate and color by the signs of the other three.
Within one color the dot product is positive. Each color class thus
has diameter strictly below that of the full example.

Grinsztajn \cite{G} gives a finite example with $321$ points in
dimension $63$. In dimension $44$, Glazyrin \cite{Gl} obtains a lower
bound of $52$ for the unrestricted problem and discusses the obstacle
to passing to finite sets. We use real lines in $\R^9$ and show that
a finite selection retains enough \emph{exact} diameter pairs.

\paragraph{Two routes to dimension 44.}
The transfer argument in Sections~\ref{sec:transfer}--\ref{sec:finish}
works in every order $n\ge7$ and yields the following result.
\begin{theorem}\label{main}
For every integer $k\ge0$ there is a finite set $S\subset\R^{44+k}$
of diameter $\sqrt2$ that cannot be covered by $45+k$ subsets of
strictly smaller diameter. In particular,
\[
                   \bfins(d)\ge d+2\qquad(d\ge44).
\]
\end{theorem}

The Lean theorems
\href{https://github.com/sashakolpakov/borsuk-finite/blob/0f9ddc1810f541b562eb2f837feb0f710895ee4f/verification/FiniteBorsuk/Finite44.lean#L65-L76}{\texttt{finite\_dim\_44} and \texttt{finite\_borsuk}}
give the case $k=0$ and the general statement, respectively.

For the stronger statement of Theorem~\ref{config} we work directly
at one finite height. Section~\ref{sieve} shows that
any sufficiently large subset of the sieve has many perpendicular
pairs. Section~\ref{sec:bipartite} bounds the number of complete
bipartite configurations. Section~\ref{sample} combines these
estimates by counting the samples that violate \eqref{indep}
or \eqref{nobip}. The finite calculation uses the same congruence
charts, Fourier estimates and double-cap bound as the transfer proof.
It requires no rate of convergence for its two weak limits.

\section{From spherical measure to finite sets of lines}\label{sec:transfer}
In the general transfer argument $n$ denotes the dimension of the
space of representatives. The sample size and height from
Theorem~\ref{config} will be used again in Section~\ref{sieve}.
Let $\sigma$ be uniform probability on $S^{n-1}$. Call a set of
directions or lines independent if it contains no perpendicular pair.
Write $\alpha_n$ for the supremum of $\sigma(A)$ over measurable
independent sets $A\subset S^{n-1}$. A line through the origin is
rational if it contains a nonzero integer vector. Let $\mathcal V_n$
be the family of nonempty finite sets of such lines in $\R^n$, and
let $i(V)$ be the maximum size of an independent subset of $V$.

\begin{theorem}[Finite transfer]\label{transfer}
For every $n\ge7$,
\[
               \inf_{V\in\mathcal V_n}\frac{i(V)}{|V|}=\alpha_n .
\]
\end{theorem}

For the lower bound, fix a measurable independent set $A$ and choose
one unit vector on each line in $V$. After a common random rotation
the expected number in $A$ is $|V|\sigma(A)$, and those landing in
$A$ are independent. Take the supremum over $A$. The reverse inequality is proved in Section~\ref{sec:finish} without using a formula for $\alpha_n$.

\begin{proof}[Deduction of Theorem~\ref{main} from Theorem~\ref{transfer}]
The centered projector construction \cite[Sections 2.3--2.4]{K} sends the line
spanned by $x\ne0$ to the traceless symmetric matrix
\[
 P(x)=\frac{xx^{\mathsf T}}{x\cdot x}-\frac{I_n}{n}.
\]
The rank-one projector determines its image line, so this map is
injective on lines. Taking traces gives, in the Frobenius metric,
\[
 \|P(x)\|^2=1-\frac1n,\qquad
 \|P(x)-P(y)\|^2=2-2\frac{(x\cdot y)^2}{(x\cdot x)(y\cdot y)} .
\]
At $n=9$ the target has dimension $9\cdot10/2-1=44$. Thus we seek a
finite family in which every subfamily of at least one forty-fifth
of the lines contains a perpendicular pair.

The double-cap theorem \cite[Corollary 4.2]{double} gives $\alpha_n$
as the area fraction of two opposite open caps of angular radius $\pi/4$.
We include a proof in Appendix~\ref{sec:cap-proof}. To see the
connection, adjoin the antipodes of an independent spherical set.
This preserves independence, and the symmetric set descends to
projective space with unchanged measure by the two local sheets of
the covering. Apply Theorem~\ref{thm:rank-one-cap} over $\R$.
The two open caps attain the bound by the angular triangle inequality.
Integrating the density of the first coordinate gives
\[
 \alpha_9=\frac{\int_{1/\sqrt2}^1(1-s^2)^3\,ds}
                    {\int_0^1(1-s^2)^3\,ds}
 =1-\frac{177}{128\sqrt2}<\frac1{45}.
\]
The strict comparison follows from
$177^2\cdot45^2-2\cdot128^2\cdot44^2=2377>0$.

By Theorem~\ref{transfer}, choose $V$ with $i(V)/|V|<1/45$.
In fact an indexed list with this property suffices, even if several
indices represent the same line. The set of its projector images
has diameter $\sqrt2$ because some pair is perpendicular. Pull back
any piece of smaller diameter to \emph{all} its indices. These form
an independent sublist of size less than $|V|/45$, so even $45$
overlapping pieces cannot cover all indices. This proves the case
$k=0$ without any need to remove repetitions.

For $k>0$, put $k$ new points in an orthogonal summand $\R^k$ with
Gram matrix $I_k+\tfrac19\mathbf{1}\mathbf{1}^{\mathsf T}$, where
$\mathbf{1}$ is the all-ones column. Such points exist by positive
definiteness. Their squared norms are $10/9$ and their mutual inner
products are $1/9$, so distinct new points are at distance $\sqrt2$.
The old points have squared norms $8/9$, making every new--old
distance $\sqrt2$ as well. Each new point requires a separate piece.
\end{proof}

\subsection*{How to keep perpendicular pairs}
A uniform distribution of directions alone gives no control over the
number of perpendicular pairs. For example, sample the integer points
of the annulus $N/2\le |x|\le N$ subject to
\[
                    x\equiv e_1\pmod 2.
\]
Their directions become uniform as $N\to\infty$ by Riemann sums.
Yet every dot product is odd, so there is no edge at any radius.
The distribution of residues can decide the entire question.

We instead prescribe residues on a quadratic surface at each prime.
At precision $j$ this gives a finite list in the annulus. Write
$r_{j,N}$ for its largest independent proportion. We will prove
\begin{equation}\label{goal}
       \limsup_{j\to\infty}\limsup_{N\to\infty} r_{j,N}\le\alpha_n .
\end{equation}
The order of the limits lets us deal with two different difficulties.

\paragraph{Counting exact edges.}
At fixed $j$ we retain both $x/N$ and every residue of $x$ in the
weak limit of a putative large independent sublist. Integration of
$\exp(2\pi i\theta x\cdot y)$ over a period detects exactly the
integer equation $x\cdot y=0$. Section~\ref{sec:count} passes this
count to the limit. Section~\ref{sec:chart} chooses the congruences
and gives the uniform estimate needed to let $j$ tend to infinity.

\paragraph{Testing a set against itself.}
In the second limit an arithmetic parameter $b$ indexes densities
$f(\,\cdot\,,b)$ on the real annulus. The prescribed residues are
chosen so that the arithmetic test on two parameters depends only on
their difference $c$. Grouping the Fourier terms by complete sets of
residues turns the count into a nonnegative average of the real
perpendicularity correlation between slices $b$ and $b+c$.
Section~\ref{sec:real} shows that every fixed neighborhood of $c=0$
keeps positive mass. The correlation is continuous in the shift after
averaging over $b$. It must therefore vanish at $c=0$. We can now
apply the spherical independence bound within almost every single
slice. Section~\ref{sec:finish} proves \eqref{goal} and removes
repeated lines.

\section{A counting identity for arbitrary independent subsets}\label{sec:count}
Fix $n\ge7$, put $Q(x)=x\cdot x$ and let
\[
 D=\{u\in\R^n:1/2\le |u|\le1\},\qquad d\mu(u)=\id_D(u)\,du/|D|.
\]
Here $|D|$ is ordinary volume. Write $\Zh=\prod_p\Z_p$, with
$\Z_p$ the compatible sequences of residues modulo $p^r$.
The uniform probability on this compact group gives equal mass to all
classes modulo each integer $q$, by the Chinese remainder theorem.
We regard every integer as its sequence of residues. A cylinder means a
set determined by residues modulo a single positive integer.

Fix a cylinder $C\subset\Zh^n$ of positive uniform mass $\rho$ and
let $\nu_C$ be uniform probability conditioned on $C$. From the list
\[
 {\cal L}_{C,N}=\{x\in\Z^n:x/N\in D,\ x\in C\}
\]
take any sublist $A_N$ with no perpendicular pair. Here and below
$N$ tends to infinity through the positive integers. Put
\[
 \lambda_N=\frac1{\rho |D|N^n}\sum_{x\in A_N}\delta_{(x/N,x)}
 \quad\text{on }D\times\Zh^n .
\]
For the whole list these measures converge weakly to $\mu\otimes\nu_C$.
Indeed, let a test function be continuous in $u$ and determined by
$\xi\bmod q$ in its second variable. Take a common multiple $\ell$ of
$q$ and the defining modulus of $C$. For each allowed residue $r\bmod\ell$
the rescaled points form a translated grid of mesh $\ell/N$. Since
$\partial D$ has volume zero, its Riemann sum divided by $N^n$
tends to $\ell^{-n}$ times the integral over $D$ of the test function
at residue $r$. Adding the allowed residues gives the asserted limit.
Such tests are uniformly dense among continuous functions by compactness.
In particular the list size is asymptotic to $\rho|D|N^n$.
Any subsequential weak limit $\lambda$ of the sublist measures satisfies
$0\le\lambda\le\mu\otimes\nu_C$, by testing on nonnegative functions.
Such subsequences exist by compactness and bounded mass.

Write $\ee(s)=\exp(2\pi i s)$ and, for reduced $a/q$ modulo one,
including $0/1$, define
\[
 I_{a/q}(t;\lambda)=\iint
 \ee\big(tu\cdot v+(a/q)\xi\cdot\eta\big)
 \dd\lambda(u,\xi)\dd\lambda(v,\eta).
\]
The arithmetic dot product in this formula is read modulo $q$.

\begin{lemma}\label{circle}
Every such limit satisfies the absolutely convergent identity
\[
 \sum_{q\ge1}\ \sum_{a\bmod q}^{*}
 \int_{\R} I_{a/q}(t;\lambda)\,dt=0 ,
\]
where the star denotes reduced residues.
\end{lemma}
\begin{proof}
Set
\[
 S_N(\theta)=(\rho |D|N^n)^{-2}
             \sum_{x,y\in A_N}\ee(\theta x\cdot y).
\]
Because $x\cdot y$ is a nonzero integer for every ordered pair
(including $x=y$), character orthogonality gives
\[
  0=N^2\int_{\R/\Z}S_N(\theta)\,d\theta,\qquad
  S_N(a/q+t/N^2)=I_{a/q}(t;\lambda_N).
\]
The second equality explains the normalization. Near a rational
frequency the natural scale of the real phase is $N^{-2}$.

For $1\le q\le N$ and $|\beta|\le1/(Nq)$ we claim that
\begin{equation}\label{minor}
 |S_N(a/q+\beta)|\ll_{n,\rho}
         \big(q(1+N^2|\beta|)\big)^{-n/2}.
\end{equation}
Put $\theta=a/q+\beta$. Among the frequencies $j\theta\bmod1$,
$-N\le j\le N$, any interval of length $1/N$ contains points from
at most four residue classes of $j$ modulo $q$. Indeed $aj/q$
must lie within $1/q$ of the interval. In one such class, after
subtracting integers the frequencies form an arithmetic progression
of step $q\beta$ and total length at most $2/q$. It meets at most four
integer translates of the interval. Thus the occupancy, counting
repetitions, is bounded by
\[
 L\le4\min\{3N/q,4(1+(Nq|\beta|)^{-1})\}
   \le \frac{64N}{q(1+N^2|\beta|)}.
\]
At $\beta=0$ use the first term. Otherwise distinguish
$N^2|\beta|\le1$ and $1<N^2|\beta|\le N/q$.

For a trigonometric polynomial $P$ of degree at most $N$ and an
interval $J$ of length $1/N$, comparison with its mean square gives
\[
 \sup_J |P|^2\le N\int_J |P|^2+2\int_J|P P'|.
\]
Sum over the partition into $N$ equal intervals. By Cauchy--Schwarz
and Parseval the sum of the suprema is at most
$N\|P\|_2^2+2\|P\|_2\|P'\|_2\le14 N\|P\|_2^2$. The occupancy bound
gives $\sum_j|P(j\theta)|^2\le14 LN\|P\|_2^2$, hence
\begin{equation}\label{onecoord}
 \|(\ee(\theta jk))_{|j|,|k|\le N}\|_{\mathrm{op}}
 \le \frac{30N}{\sqrt{q(1+N^2|\beta|)}} .
\end{equation}
The matrix for $\ee(\theta x\cdot y)$ on the lattice box is its
$n$-fold tensor power. Applying its norm bound to the indicator of
$A_N$, of squared norm at most $(2N+1)^n$, proves \eqref{minor}.

These arcs cover the circle. Indeed two of the $N+1$ multiples
$0,\theta,\ldots,N\theta$ lie in the same interval of the partition
into $N$ equal intervals. Subtract and reduce the resulting fraction
to obtain $|\theta-a/q|\le1/(Nq)$ modulo one with $q\le N$.
For a fixed positive integer $H$, the shorter arcs $q\le H$, $|\beta|\le H/N^2$
are disjoint and contained in the corresponding arcs for sufficiently
large $N$. On each shorter arc set $t=N^2\beta$. Weak convergence
of product measures gives $S_N(a/q+t/N^2)\to I_{a/q}(t;\lambda)$
for every fixed $t$. For $N\ge q\max(1,|t|)$ the bound
\eqref{minor} applies, so the limit is bounded by
$C_{n,\rho} q^{-n/2}(1+|t|)^{-n/2}$.
The absolute error in $N^2\int S_N$ from the
complement of these shorter arcs is bounded, up to a constant depending
on $n,\rho$, by the tail outside $q\le H,\ |t|\le H$ of
\[
 \sum_{q\ge1}\varphi(q)q^{-n/2}
 \int_\R(1+|t|)^{-n/2}\,dt .
\]
Here $\varphi$ is Euler's totient. This follows by integrating
\eqref{minor} over the covering arcs, allowing overlaps in this
upper bound. The series converges. Passing first to the subsequence
limit and then letting $H\to\infty$ proves the lemma.
\end{proof}

\section{Congruence conditions}\label{sec:chart}
Put $m=n-2$. At every prime $p$ choose $u_p,v_p\in\Z_p^n$ with
\[
 Q(u_p)=Q(v_p)=0,\qquad u_p\cdot v_p=1.
\]
For odd $p$, choose $a^2+b^2=-1$ in $\Z_p$ and take
$u_p=(a,b,1,0,\ldots,0)$ and $v_p=e_3-u_p/2$.
The equation has a solution modulo $p$ since the sets of squares
and of $-1$ minus a square each have $(p+1)/2$ elements.
At least one coordinate is nonzero, so one lifts successively by
correcting that coordinate one digit at a time.

For $p=2$ take $r\in\Z_2$ with $r^2=-7$. For existence, the
polynomial $1+s+2s^2$ has a simple root modulo two and lifts
one digit at a time, giving $r=1+4s$.
With zeros appended as needed, take
\[
 u_2=(r,1,1,1,2,0,0),\qquad
 w=e_1+e_5,\quad c=r+2,\qquad v_2=w/c-u_2/c^2 .
\]
The identities follow from $Q(w)=2$ and $u_2\cdot w=c$, a unit.
In particular the orthogonal complement $L_2$ of the pair contains
\[
 z_0=(0,1,1,-2,0,1,r),\qquad e_6,\qquad
 Q(z_0)=0,\quad z_0\cdot e_6=1 .
\]

At any prime let $L_p$ denote the orthogonal complement of $u_p,v_p$.
The plane of this pair has invertible Gram matrix, giving a direct
orthogonal splitting of $\Z_p^n$ into this plane and $L_p$.
In particular $L_p$ has a basis of $m$ elements and its dot product
is nonsingular modulo $p$. For example, extend the pair modulo $p$
to a basis and lift the extra vectors, subtracting their components
in the plane. The resulting full basis has unit determinant.
Define
\[
 \psi_p(b)=u_p+2b-2Q(b)v_p,\qquad b\in L_p .
\]
The essential identities are
\begin{equation}\label{chart}
 \psi_p(b)\cdot\psi_p(b')=-2Q(b-b'),\qquad
 \psi_p(b)\cdot v_p=1.
\end{equation}
Let $B=\prod_p L_p$ with its uniform product probability $db$ and
$\psi=(\psi_p)_p$. Write $\nu$ for the law of $\psi(b)$.
This map is continuous and injective since its $L_p$-component
is $2b$. Thus it is a homeomorphism onto its compact image.

For integers $j\ge3$, put $M_j=\prod_{p\le j}p^j$ and let $C_j$
be the cylinder given by $\xi\bmod M_j\in\psi(B)\bmod M_j$.
For each odd prime power $p^s$ the law of $\psi_p$ modulo $p^s$
is uniform on $p^{ms}$ points, by the $L_p$-component.
For $2^s$ it is uniform on $2^{m(s-1)}$ points, since two images
coincide exactly when the arguments coincide modulo $2^{s-1}$.
By equal fiber sizes, $\nu_j=\nu_{C_j}$ is the law of $\psi(b)$
modulo $M_j$ extended uniformly to the finer residues.
Equivalently, for $U$ uniform on $\Zh^n$ and independent of $b$,
\begin{equation}\label{noise}
               \nu_j=\operatorname{law}\bigl(\psi(b)+M_j U\bigr).
\end{equation}
This gives weak convergence $\nu_j\to\nu$, since every fixed positive
integer eventually divides $M_j$.

\paragraph{How to generate a finite list.}
Only finite arithmetic is needed for given $j,N$. Compute the above
choices of $u_p,v_p$ modulo $p^j$ and combine the $v_p$ into a single
vector $v^{(j)}$ modulo $M_j$ by the Chinese remainder theorem. Keep
the integer vectors $x$ with $N/2\le |x|\le N$ satisfying
\begin{equation}\label{recipe}
 x\cdot v^{(j)}\equiv1\pmod {M_j},\qquad
 x\equiv u_2\pmod 2,\qquad 2M_j\mid Q(x).
\end{equation}
These tests are exactly $x\in C_j$. To check this locally, write
$x=A u_p+Z+E v_p$ with $Z\in L_p$. The first test gives
$A\equiv1\bmod p^j$, and $Q(x)=2AE+Q(Z)$. For odd $p$ take
$b=Z/2$ and reduce modulo $p^j$ to obtain $E\equiv-2Q(b)$.
At two, the parity test gives $Z\in 2L_2$. Taking $b=Z/2$ again,
we need $Q(x)\equiv0\bmod 2^{j+1}$ to divide by two and obtain
$E\equiv-2Q(b)\bmod 2^j$. Conversely, a vector congruent to
$\psi_2(b)$ modulo $2^j$ has the same squared norm modulo $2^{j+1}$,
by expansion of the square. This explains the extra factor of two.
The calculation is local, so \eqref{recipe} and the uniform
parameter law hold with any even modulus in place of $M_j$,
using its actual prime powers in the construction.

\paragraph{A bound independent of the precision.}
The constant in \eqref{minor} depends on the mass of $C_j$, which
tends to zero. Once the first limit has been taken we can use the
$m$ free coordinates of $b$ to get a bound uniform in $j$.

\begin{lemma}\label{limit}
Suppose $0\le\lambda_j\le\mu\otimes\nu_j$ satisfy the identity
of Lemma~\ref{circle} and converge weakly to $\lambda$ along a
sequence of indices tending to infinity.
Then $0\le\lambda\le\mu\otimes\nu$ and $\lambda$ satisfies the
same identity.
\end{lemma}
\begin{proof}
The order bound passes to the limit by testing continuous functions.
Let $\tau$ be $\nu$ or any $\nu_j$. For
$0\le\eta\le\mu\otimes\tau$ we claim
\begin{equation}\label{uniform}
 |I_{a/q}(t;\eta)|\ll_n
     q^{-m/2}(1+|t|)^{-n/2}.
\end{equation}
Write the density of $\eta$ relative to $\mu\otimes\tau$ as
$h$, where $0\le h\le1$. Sample the two arithmetic variables as
$\psi(b)+w$ and $\psi(b')+w'$ independently, using \eqref{noise}
or taking $w=w'=0$ for $\nu$. Fix $w,w'$. Then
\begin{align*}
 (\psi(b)+w)\cdot(\psi(b')+w')
 &=4b\cdot b'+w\cdot w'\\
 &\quad+\bigl(-2Q(b)+\psi(b)\cdot w'\bigr)
       +\bigl(-2Q(b')+w\cdot\psi(b')\bigr).
\end{align*}
Only $4b\cdot b'$ mixes the two variables. Absorb the other phases
into the two copies of $h$, which still have absolute value at most
one. Reduce $4a/q$ to $a'/q'$ with $q'=q/\gcd(q,4)$. In each variable
average the resulting function over the fibers of $b\bmod q'B$,
keeping the real coordinate fixed. The functions on
$D\times(B/q'B)$ have $L^2$ norms at most one for product probability.

The remaining finite kernel $\ee(a'z\cdot z'/q')$ on $B/q'B$ has
operator norm $(q')^{-m/2}$ for uniform probability. Indeed the
group has order $(q')^m$, and the rows are distinct orthogonal
characters by the invertible local Gram matrices. This bound is at
most $2^m q^{-m/2}$. On $L^2(\mu)$ the real kernel $\ee(tu\cdot v)$
has operator norm at most one, and for $t\ne0$ at most
$|D|^{-1}|t|^{-n/2}$ by extending by zero, using Plancherel on $\R^n$
and changing variables. Applying the two bounds successively in the
two factors gives the product bound. Averaging over $w,w'$ proves
\eqref{uniform}. Since $m=n-2\ge5$,
$\sum_{q\ge1}\varphi(q)q^{-m/2}<\infty$. Each fixed integral
kernel is continuous, so dominated convergence proves the lemma.
\end{proof}

\section{Recovering real orthogonality}\label{sec:real}
Let $\kappa$ be the following probability on $D^2$. Take a uniform
point on $S^{n-1}$ and then a uniform point on its perpendicular
unit sphere. Multiply the two directions by independent radii having
densities proportional to $s^{n-2}$ for $1/2\le s\le1$.
Both marginals have bounded densities relative to $\mu$.

\begin{lemma}\label{real}
For $g,h\in L^2(\mu)$, with a constant $c_D>0$ independent of them,
\[
 \int_\R\left[\iint_{D^2}\ee(tu\cdot v)g(u)h(v)
              \dd\mu(u)\dd\mu(v)\right]dt
    =c_D\iint_{D^2}g(u)h(v)\dd\kappa(u,v).
\]
\end{lemma}
\begin{proof}
For continuous $g,h$, the expression in brackets is the Fourier
transform, up to reflection, of the weighted distribution of $u\cdot v$.
Its density is continuous near zero. Indeed write $u=s\omega$ and
$v=r(a\omega+\sqrt{1-a^2}\,\theta)$ with $\theta$ uniform in the
perpendicular sphere. Here $a$ has density proportional to
$(1-a^2)^{(n-3)/2}$, and $u\cdot v=sra$. Set
\[
 J_\ell=\int_{1/2}^1 r^\ell\,dr,\qquad
 H_n=\int_{-1}^1(1-a^2)^{(n-3)/2}\,da .
\]
Substitute $z=sra$. For $|z|<1/4$ the resulting integrand is
continuous and uniformly bounded, since $sr\ge1/4$, so the density
is continuous there by dominated convergence. At zero the factor
$1/(sr)$ converts the two radial densities from exponent $n-1$ to
$n-2$. With the normalization of $\kappa$ this gives
\[
 c_D=\frac1{H_n}\left(\frac{J_{n-2}}{J_{n-1}}\right)^2 .
\]
Fourier inversion at zero gives the identity,
since the real operator estimate in Lemma~\ref{limit} ensures
integrability of the transform. The same estimate and the bounded
marginals give continuity of both bilinear forms on $L^2$, proving
the general case by approximation.
\end{proof}

Let $\lambda\le\mu\otimes\nu$ be a positive measure satisfying the
identity of Lemma~\ref{circle}. Pull it back along
$(u,b)\mapsto(u,\psi(b))$ and denote its density relative to
$\mu\otimes db$ by $f$, with $0\le f\le1$. For $c\in B$ set
\[
 F(c)=\int_B\iint_{D^2} f(u,b) f(v,b+c)\dd\kappa(u,v)\,db.
\]
This function is nonnegative and continuous. Indeed translations in
$B$ are continuous in $L^2(\mu\otimes db)$ by approximation with
finite-residue functions. Cauchy--Schwarz and the bounded marginals
transfer this continuity to $F$.

A single Fourier term can have either sign in its real part. To
recover a nonnegative quantity, group together all denominators
dividing $M_j$. The reduced fractions in this group are exactly the
$M_j$ distinct frequencies $a/M_j$ modulo one. Thus
\[
 \sum_{q\mid M_j}\ \sum_{a\bmod q}^{*}
       \ee\big((a/q)\xi\cdot\eta\big)
     =M_j\id_{\{M_j\mid\xi\cdot\eta\}} .
\]
Let $T_j$ denote the corresponding partial sum of the integrals
in Lemma~\ref{circle}, evaluated at the \emph{limiting} measure
$\lambda$. By absolute convergence $T_j\to0$, since every fixed
denominator eventually divides $M_j$.

For a residue vector $r\bmod M_j$ put
$g_r(u)=\int_{\psi(b)\equiv r\bmod M_j} f(u,b)\,db$.
Using Lemma~\ref{real} for the finitely many pairs of residue
vectors gives
\[
 \frac{T_j}{c_D}
 = M_j \sum_{r\cdot s\equiv0\bmod M_j}
       \int_{D^2}g_r(u)g_s(v)\,d\kappa(u,v).
\]
Now substitute $b'=b+c$ in the two arithmetic variables.
By \eqref{chart} the congruence is precisely $M_j\mid 2Q(c)$.
In particular its indicator is independent of $b$. We have proved
\begin{equation}\label{positive}
 0\le\int_B F(c)\,d\eta_j(c)=\frac{T_j}{c_D}\longrightarrow 0,
 \qquad
 d\eta_j(c)=M_j\prod_{p\le j}
      \id_{\{2Q(c_p)\equiv0\bmod p^j\}}\,dc .
\end{equation}
What matters now is how much mass these measures give to small
shifts. We do not need them to concentrate at zero.

\begin{lemma}\label{diag}
The measures $\eta_j$ in \eqref{positive} give every fixed
neighborhood of $0\in B$ mass bounded below by a positive constant
for all sufficiently large $j$. Consequently $F(0)=0$.
\end{lemma}
\begin{proof}
We may restrict to a neighborhood requiring $c_p\in p^{k_p}L_p$
at finitely many primes, including two. Put $k_p=0$ elsewhere.
At any odd prime the last four coordinates lie in $L_p$.
In these coordinates take $U=(a,b,1,0)$ and $W=(-b,a,0,1)$,
using the solution of $a^2+b^2=-1$ fixed above. Both vectors are
null and they are orthogonal to one another. Thus translating by
a linear combination of them preserves $z\cdot U$ and $z\cdot W$.
These two coordinates of a uniform $z\in L_p$ are independent
uniform elements of $\Z_p$, as is seen by varying the last two
entries of $z$ alone. With probability $1-p^{-2}$ one or both
are units. On each such fiber take $V=U$ or $W$ with $z\cdot V$
a unit. The translation $z\mapsto z+tV$ preserves conditional
uniform measure and adds $2t(z\cdot V)$ to $Q(z)$. Averaging over
uniform $t$ makes $Q(z)$ uniform at every finite precision.
All the conditioning here can be done modulo $p^j$.
Substituting $c_p=p^{k_p}z$ gives for $j>2k_p$ a contribution at least
\[
 p^j p^{-mk_p}(1-p^{-2})p^{-(j-2k_p)}
   = p^{-(m-2)k_p}(1-p^{-2}).
\]
The product of $1-p^{-2}$ over the odd primes is strictly positive,
since $\sum_p p^{-2}$ converges.

At two take $k=k_2$ and restrict $c_2$ to $2^k(z_0+4w)$, $w\in L_2$,
using the vector $z_0$ above. Then
\[
 2Q(c_2)=2^{2k+4}(z_0\cdot w+2Q(w)).
\]
The expression in parentheses has unit derivative in the $e_6$
direction, and is a nonzero linear functional modulo two. Hence
it vanishes modulo $2^a$ with probability $2^{-a}$ for every $a\ge0$,
by the same one-digit lifting argument. The coset occupies a proportion $2^{-m(k+2)}$ of $L_2$.
For $j\ge2k+4$ its contribution is therefore
\[
  2^j\, 2^{-m(k+2)}\,2^{-(j-2k-4)}=2^{4-2m-(m-2)k}.
\]
Together the local bounds prove the assertion.
If $F(0)>0$, continuity would now contradict \eqref{positive}.
\end{proof}

\section{From incidence zero to a finite example}\label{sec:finish}
We give details of the passage from almost-everywhere to pointwise
avoidance, also used in \cite[Lemma 3.1]{double}. Let $\omega$ be uniform
probability on ordered perpendicular pairs of unit vectors in $\R^n$.
If a measurable $A\subset S^{n-1}$ satisfies $\omega(A\times A)=0$,
its set of density-one points contains no perpendicular pair.
Indeed, suppose $x\perp y$ were two such points. The manifold of
perpendicular pairs is smooth of dimension $2n-3$, and $\omega$ has
smooth positive density there. This follows by the description as a
sphere with a perpendicular sphere over each point, using smooth local
orthonormal frames. Its mass on the product of radius-$r$ balls
around $x$ and $y$ is at least $c r^{2n-3}$ for small $r$, by a local
chart. The part where the first point lies outside $A$ has mass
$o(r^{n-1})O(r^{n-2})$, since a perpendicular unit sphere meets the
second ball in area at most $O(r^{n-2})$, uniformly in the first point.
The same holds interchanging the two. This contradicts zero incidence.
The density theorem gives a pointwise independent representative
of the same measure.

Since $F(0)=0$, for almost every $b\in B$ the function
\[
 h_b(\theta)=\int_{1/2}^1 f(s\theta,b)s^{n-2}\,ds
\]
satisfies $\int h_b(\theta)h_b(\theta')\,d\omega(\theta,\theta')=0$.
The preceding argument bounds the measure of $\{h_b>0\}$ by $\alpha_n$.
The radial densities $s^{n-2}$ and $s^{n-1}$ are mutually absolutely
continuous on this interval. As $0\le f\le1$, we obtain
\begin{equation}\label{mass}
 \int_D f(u,b)\,d\mu(u)\le\alpha_n
 \quad\text{for almost every }b,\qquad \lambda(1)\le\alpha_n .
\end{equation}

\begin{proof}[Completion of the proof of Theorem~\ref{transfer}]
Recall that $r_{j,N}$ is the largest independent proportion of the
list $\mathcal L_{C_j,N}$, which is nonempty for all sufficiently
large $N$ at fixed $j$. We first prove \eqref{goal} by contradiction.
Otherwise choose $\delta>\alpha_n$ and a subsequence of $j$ for
each of which arbitrarily large $N$ admit proportion at least
$\delta$. For each such $j$ pass first to the weak limit in
Lemma~\ref{circle}. The whole-list mass tends to one, so each
resulting $\lambda_j$ has mass at least $\delta$. Take a further
weak limit as $j\to\infty$. Lemma~\ref{limit} gives the identity
for this last measure and \eqref{mass} contradicts its mass.

For distinct rational lines we may discard all nonprimitive vectors.
At every prime $p\le j$ primitivity is automatic by \eqref{chart}.
For fixed $j$ the limiting proportion divisible in every coordinate
by a given prime $p>j$ is $p^{-n}$ by the Chinese remainder theorem.
The upper limit of the proportion removed is at most
$\sum_{p>j}p^{-n}$. Indeed for $p>L$ the total number to consider
is bounded by $\sum_{L<p\le N}(3N/p)^n$, so the tail tends to zero
after division by the whole-list size and then $L\to\infty$ at
fixed $j$. The displayed sum over $p>j$ tends to zero with $j$.
Moreover the condition $v_2\cdot x\equiv1\bmod 2^j$ prevents both
$x$ and $-x$ from occurring. Distinct remaining vectors therefore
determine distinct lines. If $e_{j,N}$ is the discarded proportion
and $V_{j,N}$ is the resulting set of lines, then whenever it is
nonempty,
\[
 \frac{i(V_{j,N})}{|V_{j,N}|}\le \frac{r_{j,N}}{1-e_{j,N}} .
\]
Taking upper limits first in $N$ and then in $j$ gives the desired
upper bound by \eqref{goal}. The random rotation argument in
Section~\ref{sec:transfer} proves the reverse inequality.
\end{proof}
\section{An explicit height sieve}\label{sieve}

We now return to the dimension-44 count. The representatives are
in $\Z^9$, the height is $N=10^{4\,000\,000}$, and $n$ again denotes
the number of available lines in Theorem~\ref{config}. In this part
$m=10^{16\,000\,000}$ is the number to be selected. The key estimate
is that every subset of size at least $(1/45-10^{-7})n$ contains
many ordered perpendicular pairs. This small margin below $1/45$
allows us to pass to just $m$ lines.

Put
\[
 J=\prod_{p\le 3000}p^{\lfloor\log_p(10^{11})\rfloor},\qquad M=J^{32},
 \qquad D=\{z:1/2\le |z|\le1\},\qquad V=\vol(D).
\]
Thus $3<V<4$. Use \eqref{recipe} at modulus $M$ in place of $M_j$.
At every odd prime fix the lexicographically first pair of least
nonnegative residues with $a^2+b^2=-1\bmod p$, then the first
admissible pair of next digits at each lift. At two use the unique
lift of the simple root in Section~\ref{sec:chart}. Write $u,v$
for the two combined residue vectors. Our set $\mathcal A$ consists
of the primitive vectors $x$ with $x/N\in D$ and
\[
 x\cdot v\equiv1\bmod M,\qquad x\equiv u\bmod 2,\qquad 2M\mid Q(x).
\]
Primitivity and $M>2$ select at most one representative of each line.
The file \texttt{sieve44.json} gives the $444\,474$-bit modulus
and the two vectors, which \texttt{smaller44.py} recomputes.

Write $B$ for the product of the rank-seven complements from
Section~\ref{sec:chart}, reduced at the modulus in use.
By \eqref{chart} a uniform $b\in B\bmod M$ gives uniform allowed
residues $\psi(b)$ before imposing primitivity.
The parameter is unique modulo $M/2$. The density is
$\rho=1/(128M^2)$ and prescribing $b\equiv b_0\bmod R$ for
$R=J^i$, $0\le i<16$, reduces it to $\rho_R=\rho/R^7$.
Call this class a prefix. Conditional on it, write $b=b_0+Rz_1$,
$b'=b_0+Rz_2$ with a fixed lift of $b_0$ and independent uniform
parameters modulo $M/R$. The nonnegative kernel
\[
 K=J\one_{\{J\mid 2Q(z_1-z_2)\}}
\]
has constant row and column means $\lambda\ge1/2$.

For odd prime powers the local mass is at least $1-p^{-2}$
by the two null vectors in Lemma~\ref{diag}. The product is at least
$\prod_{a\ge2}(1-a^{-2})=1/2$. At two we need a sharper estimate.
In the notation of Section~\ref{sec:chart} the plane of $z_0,e_6$
has Gram matrix $\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)$.
Write the difference $z_1-z_2=A z_0+C e_6+w$ in the induced
orthogonal splitting. The complementary summand contains $e_8$.
Thus $C$ and $Q(w)$ are both odd with probability $1/4$.
On this event $2Q(z_1-z_2)=4AC+2C^2+2Q(w)$ is uniform on multiples
of four as $A$ varies. This gives local mass at least one since
$4\mid J$.

\paragraph{The size of the height set.}
For an exact coefficient formula for $n$, work in
$\Z[t,y]/(y^M-1)$ and form the nine one-variable sums in the product
\[
 F_d(t,y)=\prod_{i=1}^9
 \sum_{\substack{|a|\le N,\ d\mid a\\ a\equiv u_i\bmod 2}}
                 t^{a^2}y^{a v_i}.
\]
Use the coefficient of the canonical representative with degree
in $y$ below $M$. Then
\[
 n=\sum_{1\le d\le N}\mu_{\rm ar}(d)
      \sum_{\substack{N^2/4\le b\le N^2\\2M\mid b}}
           [t^b y^1]F_d(t,y),
\]
where $\mu_{\rm ar}$ is the M\"obius function. Multiplying the nine
sums records the squared height and linear residue, and inversion
removes nonprimitive vectors. A small instance of this coefficient
calculation is checked in \texttt{smaller44.py}.

\paragraph{Scales and notation.}
Put $T=10^{680\,000}$ and set
\[
 r_0=10^{-5},\qquad s_i=10^{-4}3^{-i}r_i,\qquad
 r_{i+1}=10^{-15}s_i^2\qquad(0\le i<16).
\]
We will repeatedly use
\begin{equation}\label{powers}
 M\le10^{160\,000},\quad R\le 10^{72\,000},\quad
 10^{-950\,000}\le s_i\le 10^{-9}\quad(i<16).
\end{equation}
There are 430 primes through 3000 by the elementary sieve,
so $\log_{10}M\le32\cdot11\cdot430$. Also
$-\log_{10}s_i\le(28+2\log_{10}3)2^i$ by summing the recursion. Write $\Ball(x,s)$ for the ball of
radius $s$ in nine-space and $\omega_d$ for unit $d$-ball volume.

\subsection{Sixteen truncations}\label{sec:trunc}

We locate two small balls above the same arithmetic class. The
thresholds $c_i$ below are chosen so that a ball in which only a
fraction $w$ survives refinement cannot increase the truncated
density. The total possible increase then gives a single inequality
summed over all sixteen scales.
Let $A\subseteq\mathcal A$ have size at least $(1/45-10^{-7})n$.
Trim away centers $x/N$ within $2MT/N$ of the boundary of $D$.
For each $b$ let $f(z,b)$ indicate the union of the centered half-open
cubes of side $M/N$ about the remaining $x/N$ in residue $\psi(b)$.

We claim
\begin{equation}\label{initial}
  (1-10^{-9}) V\rho N^9\le n\le4\rho N^9,\qquad
  \int f\ge 1/45-2\cdot10^{-7}.
\end{equation}
Here $\int$ uses Lebesgue measure divided by $V$ on $\R^9$ and
uniform probability on the parameter. Each residue gives a grid of
mesh $M/N$, so the integral equals the trimmed count divided by
$V\rho N^9$. The two boundary spheres have combined $h$-neighborhood
volume at most $500h$ for $h\le 10^{-2}$ by the ball volume formula.
This costs at most $500(2MT/N+2M/N)$ in units of $\rho N^9$, including
the grid error. A common prime divisor must exceed $3000$.
For $3000<p\le N/M$ the Chinese remainder theorem bounds the
number of such vectors by $\rho M^9(3N/(Mp))^9$. For $N/M<p\le N$
use $(3N/p)^9$. Summing these losses and dividing by $\rho N^9$ gives
at most $3^9/(8\cdot3000^8)+3^9/(8\rho\lfloor N/M\rfloor^8)$.
This proves \eqref{initial} and the stated range of $n$.

Let $f_i$ be the average of $f$ on the product cells given by
real cubes of side $r_i$ based at the origin and residue classes
of $b$ modulo $J^i$. The grids are nested since the reciprocal
widths and successive ratios $r_i/r_{i+1}$ are integers. Set
\[
 w=0.502,\quad \eps=10^{-6},\qquad
 c_i=\eps+(1-\eps)w^{16-i},\qquad F_i=\int\min(f_i,c_i).
\]
For each $i<16$ a center $x$ at a given prefix is eligible if it lies
in $D$, at distance at least $4r_i$ from its boundary and at distance
at least $s_i$ from the faces of its real cell. Call it good if also
\begin{equation}\label{good}
 \Pr[f_{i+1}(z,b)\ge\eps]\ge w
\end{equation}
for uniform $z\in\Ball(x,s_i)$ and uniform $b$ in that prefix.
Write $G_i$ for the normalized volume of the good centers averaged
over prefixes.

\begin{lemma}\label{centers}
For at least one $i<16$ we have $G_i>\alpha+2\cdot10^{-7}$, where
$\alpha=1-177/(128\sqrt2)$ is the real double-cap bound in nine-space.
\end{lemma}
\begin{proof}
At an eligible center, let $a$ be the local average of $f_{i+1}$
in the experiment of \eqref{good}. At a bad center the average
of $\min(f_{i+1},c_{i+1})$ is at most
$w c_{i+1}+(1-w)\eps=c_i$, and at most $a$. At every eligible center
it is therefore at most
\[
 \min(a,c_i)+(c_{i+1}-c_i)\one_{\rm good}.
\]
Integrate on eligible centers. Within any real cell and prefix the
integral of $a$ on eligible centers is at most the cell integral of
$f_{i+1}$ by Fubini, since all averaging balls stay in that cell.
The integral of $\min(a,c_i)$ there is thus bounded by the cell
integral of $\min(f_i,c_i)$. Averaging on all centers would recover
$F_{i+1}$ on the left. The integrand is at most $c_{i+1}$, so the omitted centers cost at most
\[
 e_i=c_{i+1}\big(500\cdot 7r_i/V+19\cdot10^{-4}3^{-i}\big).
\]
Indeed the real support, expanded by $s_i$, lies in the $7r_i$
enlargement of $D$. Strips along cube faces have fraction at most
$18s_i/r_i$ in each cube, and all contributing cubes together
have volume at most $V+500\cdot 7r_i$. This proves
\[
 F_{i+1}\le F_i+(c_{i+1}-c_i)G_i+e_i .
\]
Now $F_{16}=\int f$, $F_0\le c_0(1+500\cdot 7r_0/V)$ and
$\sum_i e_i<6.5\cdot10^{-7}$.
For this last estimate use $c_{i+1}\le 0.000034\cdot2^i$,
$\sum_i 2^i r_i<1.001\cdot10^{-5}$ and $\sum_{i\ge0}(2/3)^i=3$. If the lemma failed, telescoping gives
\[
 1/45-2\cdot10^{-7}\le
 c_0(1+500\cdot7r_0/3)
 +(1-c_0)(\alpha+2\cdot10^{-7})+6.5\cdot10^{-7},
\]
which is false using $c_0<0.000017266$ and $\alpha<0.022203905$.
\end{proof}

Fix this scale and write $s=s_i$, $R=J^i$. In each prefix, discard
from the good centers those without a perpendicular good partner of
the same norm. On each sphere the discarded directions contain no perpendicular
pair. Adjoining their antipodes preserves this property, so the projective
cap bound (Appendix~\ref{sec:cap-proof}) applies. Polar integration gives
volume at most $\alpha V$ in each prefix. These sets are measurable.
Translated ball averages are continuous, so goodness is closed on the
compact set of eligible centers and the partner relation is compact. The remaining centers have average
volume greater than $2\cdot10^{-7}V$. We next count edges for any
one such pair $x,y$.

\subsection{The two real balls}

Use the symmetric perpendicularity measure
\[
 d\Lambda(z,z')=|z|^{-1}\,dz\,d\vol_{z^\perp}(z')
\]
with eight-dimensional slice volume. For bounded functions on the
two balls, Lemma~\ref{real} in unnormalized Lebesgue measure gives
the following identity. Indeed at fixed $z$, slicing in its direction
contributes the Jacobian $1/|z|$, giving
\[
 \int A(z)B(z')\,d\Lambda
 =\int_\R \iint A(z)B(z')\,\ee(t z\cdot z')\,dz\,dz'\,dt,
 \qquad \ee(a)=\exp(2\pi i a).
\]
All real integrals in the remainder of the proof use ordinary Lebesgue
measure. We give two estimates for localizing this identity.

\begin{lemma}\label{smooth}
Let $A,B$ be supported on balls about $x,y$ of radius $1.01s$.
They may also depend on independent finite probability variables
with a kernel of operator norm at most $b$ between them. Write $I(t)$
for the inner integral above including this kernel and the two
probability averages. For $W\ge1$ one has
\[
 \int_{|t|>W}|I(t)|\,dt
 \le 10s W^{-7/2} b\|A\|_2\|B\|_2,\qquad
 \int_\R |t I(t)|\,dt\le 50s^6 b\|A\|_2\|B\|_2 .
\]
In the scalar case let $\Pi$ average on disjoint cubes of side $h$
inside the two balls, with functions supported on their unions.
Then
\[
 \left|\int(AB-\Pi A\,\Pi B)\,d\Lambda\right|
 \le 1000 h s^6\|A\|_2\|B\|_2 .
\]
\end{lemma}
\begin{proof}
Rotate to coordinates $z=(a,u,Z)$ and $z'=(v,c,W')$ with
$x$ on axis one and $y$ on axis two. The phase uses
$av+cu+Z\cdot W'$. Fix $a,c$ and take the one-dimensional Fourier
transforms in $u,v$ at frequencies $-ct,-at$. In the remaining
seven variables the kernel has norm at most
$\min(6s^7,|t|^{-7/2})$, by the volumes and by Plancherel.
Tensoring with the finite kernel gives the extra factor $b$.
Cauchy--Schwarz and one-dimensional Plancherel in $t$ cost at most
$1/\sqrt{ac}\le3$. Integrating in $a,c$ costs at most $2.02s$
by Cauchy--Schwarz in their support intervals. This gives both
estimates since $|t|\min(6s^7,|t|^{-7/2})\le 4s^5$.

On each cube let $A_j$ be the successive averages of $A$ over its
first $j$ coordinates in the original grid axes. Integrating
$A_{j-1}-A_j$ in coordinate $j$ from the left face gives $F_j$
vanishing at both corresponding faces, with
$\sum_j\|F_j\|_2^2\le h^2\|A\|_2^2$ by orthogonality of the differences.
Thus $A-\Pi A=\sum_j\partial_j F_j$. Integrating by parts in the
phase gives factors $-2\pi i t$ and replaces $B$ by $z'_j B$.
Use the second estimate and
$\sum_j\|z'_j B\|_2^2\le 1.01^2\|B\|_2^2$. Applying the same argument
to the other factor proves the last inequality.
\end{proof}

\paragraph{Balancing the two marginals.}
For $\Lambda$ restricted to the two radius-$s$ balls, write $A(z)$
and $B(z')$ for its marginal densities. In particular
\[
 A(z)=\frac{\omega_8 s^8}{|z|}(1-t^2)_+^4,\qquad
 t=\frac{y\cdot z}{s|z|}.
\]
For the other marginal interchange $x,y$ and $z,z'$, writing the
corresponding scalar as $t'$. Since $|x|=|y|$ and $z\cdot z'=0$,
expansion about $x,y$ gives $|t+t'|\le12s$. In fact the two
numerators add to $-(z-x)\cdot(z'-y)$ and
$\big||z|-|z'|\big|\le2s$. Thus $|A-B|\le 1200s^9$ on incidence,
using $|z|,|z'|\ge1/2$ and $4<\omega_8<5$.
On $\Ball(x,s)\times\Ball(y,s)$ use the measure
\[
 d\mu=\frac{d\Lambda}{\max(A(z),B(z'),0.005s^8)}.
\]
Both marginals are dominated by Lebesgue measure. Its total mass is
at least $0.999\omega_9 s^9$. Indeed where $A\ge0.005s^8$ the
relative loss in the first marginal is at most $240000s$.
Else $|t|>0.9$, so the component of $(z-x)/s$ along $y/|y|$
has absolute value above $0.899$. The volume fraction of these tips
is at most
\[
 2(\omega_8/\omega_9)\int_{0.899}^1(1-v^2)^4\,dv
 \le 2(5/3)\,16(0.101)^5/5 <0.00012.
\]

\paragraph{The principal integral.}
Let $U_x,U_y$ be the unions of all grid cubes of side $h=r_{i+1}$
meeting the two radius-$s$ balls. They fit inside the $1.01s$ balls.
On $U_x\times U_y$ form
\[
 P_0=\int \E[K f(z,b) f(z',b')]\,d\Lambda ,
\]
with the prefix fixed. Average $f$ first over $b$ modulo $RJ$
(that is, within each such class), which preserves this integral.
On each fine cube and such class, if its new mean $f_{i+1}$ is at
least $\eps$, scale the function down by $\eps/f_{i+1}$, otherwise
set it to zero. The resulting function $g$ is dominated by the
class average, so using $g$ on both sides can only lower $P_0$.
Its fine cube average is $\eps\one_{\{f_{i+1}\ge\eps\}}$ and
each factor at fixed class has squared norm at most $4\eps s^9$.

Under $\mu$ and $K/\lambda$, each of the two events $f_{i+1}<\eps$ costs at most $(1-w)\omega_9 s^9$,
by the marginal bounds. Thus both fine cube averages equal $\eps$
on mass at least $0.003\omega_9 s^9$. Undoing the reweighting and
then using Lemma~\ref{smooth} for each class pair gives
\begin{equation}\label{principal}
 P_0\ge\lambda\big(0.005\cdot0.003\cdot3\,\eps^2 s^{17}
               -4000 h\eps s^{15}\big)
 \ge 4\cdot10^{-17}\lambda s^{17}.
\end{equation}
The scaling before the real estimate saves one power of the small
density $\eps$ in its error term.

\subsection{A local count of integer points}\label{sec:local}

Let $A_x,A_y$ be the trimmed lists in the chosen prefix with scaled
centers in the two balls of radius $1.005s$. We count the solutions
of $a\cdot b=0$ in $A_x\times A_y$.

\begin{lemma}\label{edge}
There are at least $10^{-18} R^2 s^{17}\rho_R^2 N^{16}$ such ordered pairs.
\end{lemma}
\begin{proof}
Put
\[
 S(\theta)=(\rho_R N^9)^{-2}
  \sum_{a\in A_x,\,b\in A_y}\ee(\theta a\cdot b).
\]
The count divided by $\rho_R^2N^{16}$ equals $N^2\int_{\R/\Z}S$.
We estimate it by a sum of real incidence integrals, keeping the
two balls localized throughout.

\paragraph{Covering arcs.}
Take $D_0=\lceil 2sN\rceil$.
Cover the circle by arcs $\theta=a/q+\beta$ with reduced $a/q$,
$q\le D_0$ and $|\beta|\le1/(qD_0)$, using Dirichlet approximation.
Put $t=N^2\beta$. On each arc
\begin{equation}\label{localminor}
 |S(\theta)|\le
 \frac{5\cdot90^9\,s^{18}}{\rho_R\big(q(1+s^2|t|)\big)^{9/2}} .
\end{equation}
Indeed translate the integer boxes about their respective centers
by integer vectors to fit in $[-D_0,D_0]^9$. This introduces only
separated phases. The one-coordinate norm estimate of
\eqref{onecoord} is
$30D_0/\sqrt{q(1+D_0^2|\beta|)}$. Take its ninth tensor power and use $2sN\le D_0\le3sN$.
Each indicator has squared norm at most $5s^9\rho_R N^9$
by the grid cubes inside a ball of radius $1.01s$.

Keep $q\le T$, $|t|\le W_q=T/(qs^2)$. These arcs are inside
the covering arcs and disjoint, since $D_0 T\le N^2s^2$ and
$2T^2<N^2s^2$. Integrating \eqref{localminor} elsewhere with at most
$q$ numerators gives error at most
$10^{21}\rho_R^{-1}s^{16} T^{-5/2}$ in the normalized count.
Indeed, substitute $u=s^2t$. Above $T$ the denominator sum is
bounded by $\sum_{q>T} q^{-7/2}$. For $q\le T$ the integral tail
costs at most $(4/7)(T/q)^{-7/2}$ before the $q^{-7/2}$ factor.

\paragraph{Centered grids.}
At denominator $q$ take $\ell=\operatorname{lcm}(M,q)$.
Use a uniform permitted residue $\xi\bmod\ell$ in the prefix, obtained
by adding independent uniform noise $M h_0$ to $\psi(b)$ modulo
$\ell$. Let $g_q(z,\xi)$ indicate the centered cubes of side $\ell/N$
about the scaled points of $A_x$ in that residue. Use $h_q(z',\xi')$
for $A_y$ with an independent draw. They are supported in the
$1.01s$ balls by \eqref{powers}. Define
\[
 I_{a/q}(t)=\iint \E\!\left[
 g_q(z,\xi)h_q(z',\xi')\ee((a/q)\xi\cdot\xi'+t z\cdot z')\right]\,dz\,dz'.
\]
Each atom has the same mass as in $S$, since
$(\ell/N)^9/(\rho_R\ell^9)=1/(\rho_R N^9)$. In a product of cubes the
dot product changes by at most $4\ell/N$ and its mean is unchanged.
By $|\ee(v)-1-2\pi i v|\le20v^2$ the replacement costs at most
$8000s^{18}(Mq t/N)^2$ pointwise. Summing and integrating on the
kept arcs costs at most $6000s^{12}M^2T^4/N^2$.

The arithmetic kernel for this denominator has operator norm at most
\[
 (d')^{-7/2},\qquad
 d=q/\gcd(q,R^2),\quad d'=d/\gcd(d,4).
\]
Indeed lift the local hyperbolic pairs to modulus $\ell$, with the
same odd-prime construction at new primes. We can then sample $b$
uniformly modulo $\ell$ in the prefix before adding the independent
noise. This preserves the law by reduction modulo $M$. Fixing the
two noises and substituting $b=b_0+Rz_1$, $b'=b_0+Rz_2$ leaves
$4R^2 z_1\cdot z_2$ as the only mixed term. Since
$d'=q/\gcd(q,4R^2)$ divides $\ell/R$, both $z_i$ reduce uniformly
modulo $d'$. After absorbing separated phases and averaging on classes modulo $d'$, the rows are distinct
orthogonal characters of a group of order $(d')^7$. The claimed
normalized norm follows by Cauchy--Schwarz, also after averaging
over the noises.

By Lemma~\ref{smooth}, extending each integral to all $t$ costs at
most $50s^{17}T^{-7/2}\gcd(q,4R^2)^{7/2}$. Summing costs at most
$6400 s^{17} R^7 T^{-3/2}$. The three errors just obtained sum
to less than $10^{-25}R^2s^{17}$. Indeed after division they are
bounded by
\[
 128\cdot10^{21}M^2R^5s^{-1}T^{-5/2},\qquad
 6000s^{-5} M^2T^4/N^2,\qquad 6400 R^5T^{-3/2},
\]
respectively, so \eqref{powers} suffices. We have reduced the
normalized count to
\begin{equation}\label{sum}
 \sum_{q\le T}\ \sum_{a\bmod q}^{*}
 \int\E[g_q(z,\xi)h_q(z',\xi')\ee((a/q)\xi\cdot\xi')]\,d\Lambda .
\end{equation}
Here the star denotes reduced fractions including $0/1$.

\paragraph{The principal group.}
All $q\mid R^2J$ use the same grid of side $M/N$. The characters
sum to $R^2K$. Denote the resulting contribution by $R^2 P$.
The grid indicators agree with $f$ on $U_x,U_y$ since the enlarged
balls allow for the grid boundaries. Positivity and \eqref{principal}
give $P\ge P_0\ge4\cdot10^{-17}\lambda s^{17}$.

\paragraph{Primes outside the sieve.}
For $1<e\le M$, $\gcd(e,M)=1$, group all denominators $q=e q_0$
with $q_0\mid R^2J$. They are at most $M^2<T$ and all use the
same grid of side $Me/N$. By the Chinese remainder theorem the
character sum factors into $R^2 K$ times the sum of characters of
exact order $e$ applied to the two extra residues' dot product.
Those residues are independent uniform vectors modulo $e$ in
\emph{nine} coordinates, independent of the old residues.
Each individual character has normalized operator norm $e^{-9/2}$,
so the extra kernel has norm at most $e^{-7/2}$.

Average the two indicators over the extra residues to get
$\bar g_e,\bar h_e$ at fixed old residues. Write
$P_e=\int\E[K\bar g_e\bar h_e]\,d\Lambda$.
Since indicators square to themselves, Cauchy--Schwarz first on
the extra residues and then under $K\,d\Lambda$ bounds the absolute
group contribution by
\[
 R^2 e^{-7/2}\sqrt{80\lambda s^{17}P_e}.
\]
Here the mass of the $1.01s$ balls under $\Lambda$ is at most
$80s^{17}$ by the slice volume bound.

We have $P_e\le 2P$. Indeed at fixed old residues both grids spread
the very same atoms with the same masses. Compare both to the central
phases for $|t|\le W=10^{10}/s^2$. A dot product moves by at most
$4M^2/N$, and each real mass is at most $5s^9$. Apply
Lemma~\ref{smooth} beyond $W$. This gives
\[
 |P_e-P|/\lambda
 \le 2000s^{18}M^2 W^2/N +100s^{10}W^{-7/2}
 <10^{-25}s^{17}.
\]
All such $e$ are odd and exceed 3000. Thus the sum of the absolute
group bounds relative to $R^2P$ is at most
\[
 \sqrt{\frac{160}{4\cdot10^{-17}}}
 \sum_{\substack{e>3000\\e\ {\rm odd}}} e^{-7/2}
 \le 2\cdot10^9\cdot\frac{1}{5}\,2999^{-5/2}<0.82 .
\]
The intervals of length two ending at the odd integers give the last
integral comparison.

\paragraph{Remaining denominators.}
For every remaining $q$ the reduced order $d$ above either exceeds
$M$ or is divisible by $p^{v_p(J)+1}$ for some $p\le3000$.
Otherwise its part on the small primes divides $J$, so the
corresponding part of $q$ divides $R^2J$ and its coprime part
was already treated. For each $d$ there are at most $R^2\varphi(d)$
fractions since multiplication by $R^2$ takes them to fractions of
order $d$. Apply the arithmetic norm pointwise after real inversion.
As $d'\ge d/4$, the total absolute cost divided by $R^2 s^{17}$
is at most
\[
 80\cdot128\left(\tfrac23 M^{-3/2}
       +2\cdot430\cdot(10^{11})^{-5/2}\right)<10^{-19}.
\]
Here $p^{v_p(J)+1}>10^{11}$ and $\sum_{k\ge1} k^{-5/2}<2$.
For the negligible first term even $J\ge 2^{36}$ suffices.
Combining the three groups and the integration errors gives a
lower bound $(0.18\cdot4\cdot10^{-17}/2-10^{-19}-10^{-25})R^2s^{17}$
on the normalized count, proving the lemma.
\end{proof}
\section{Counting complete bipartite configurations}\label{sec:bipartite}

We bound the number of copies of $K_{10,10}$ available to a sample
by counting in the full ball, without congruence conditions. The
height of a rational line is the length of either primitive integral
representative. Let $C(B)$ count ordered lists of twenty distinct
rational lines of height at most $B$ in $\Q^9$ with each of the first
ten perpendicular to each of the last ten. Edges within either list
are allowed.

\paragraph{The incidence variety.}
Write $X,Y$ for the two matrices of ten columns, each column taken up
to scaling. The reduced variety $X^{\mathsf T}Y=0$ in
$(\mathbb P^8)^{20}$ has eight geometrically irreducible components
\[
 \mathcal W_r=\{X^{\mathsf T}Y=0,\quad
   \operatorname{rank}X\le r,\quad \operatorname{rank}Y\le9-r\},
 \qquad 1\le r\le8.
\]
Each is rational over $\Q$ of dimension $70+r(9-r)$. Indeed the rank
conditions on an incident pair say exactly that there is an $r$-plane
$L$ with $\operatorname{im}X\subseteq L\subseteq(\operatorname{im}Y)^\perp$.
Choosing $L$ first gives a bundle over the Grassmannian with fiber
$(\mathbb P^{r-1})^{10}\times(\mathbb P^{8-r})^{10}$. On a graph
chart the bases of $L,L^\perp$ are the columns of
$\binom{I}{A},\binom{-A^{\mathsf T}}{I}$, respectively. The bundle
is thus rational and maps onto $\mathcal W_r$. On the nonempty open
set of ranks $(r,9-r)$ one recovers $L=\operatorname{im}X$ by minors.
This proves the dimension and rationality assertions. These open
sets belong to no other member of the list, and the rank sum is at
most nine, so the list is complete. Distinctness in $C(B)$ rules out
the two end components. See \cite{bicnotes} for the singular loci
and a quantitative error term in the following asymptotic.

Let $\mathcal H_d$ consist of the rational $d$-dimensional subspaces
of $\Q^9$. Write $D(L)$ for the covolume of $L\cap\Z^9$ in its real
span, $\omega_d$ for the unit ball volume in $\R^d$, and
$c_d=\omega_d/(2\zeta(d))$ for $d\ge2$.

\begin{lemma}\label{bipcount}
For $B\ge1$ we have $C(B)<10^{400}B^{90}$. As $B\to\infty$,
\[
 C(B)\sim \mathfrak C B^{90},\qquad
 \mathfrak C=\sum_{d=2}^7(c_d c_{9-d})^{10}
                  \sum_{L\in\mathcal H_d}D(L)^{-20}.
\]
The series converges absolutely and $\mathfrak C>0$.
\end{lemma}

\begin{proof}
First, $D(L)=D(L^\perp)\ge1$. The lattice $L\cap\Z^9$ is saturated,
so a basis extends to a basis of $\Z^9$. Its exterior product is
therefore primitive and has norm $D(L)$. The Hodge star permutes
exterior coordinates up to signs and takes this product to a primitive
generator of the exterior line of $L^\perp$, proving the claim.

For $2\le d\le7$ choose a basis $v_1,\ldots,v_d$ of each such lattice
with $\prod_j |v_j|\le 2^{d(d-1)/2}D(L)$. To see existence, project
along a shortest nonzero vector $v_1$. It is primitive, so the
projection is a lattice of covolume $D(L)/|v_1|$. Lift a basis of
the projection with components along $v_1$ of length at most
$|v_1|/2$. Each lift has length at least $|v_1|$ and hence at most
twice its projected length. Together with $v_1$ these lifts form a
basis, giving the bound by induction. Since the basis determines $L$,
\[
 \sum_{L\in\mathcal H_d}D(L)^{-10}
 \le 2^{210}\left(\sum_{0\ne v\in\Z^9}|v|^{-10}\right)^d
 <2^{364}.
\]
Indeed $2^j\le |v|<2^{j+1}$ contains at most $5^9\,2^{9j}$ vectors
for $j\ge0$, so the inner sum is at most $2\cdot5^9<2^{22}$.

Let $T_L(B)$ count ordered ten-tuples of distinct lines of height
at most $B$ spanning $L$. If such a tuple exists, rounding in a
basis of the span drawn from its representatives shows that every
point of the span is within $dB/2$ of the lattice. The nearest-point
cells about lattice points of norm at most $B$ have volume $D(L)$
each, disjoint interiors, and union inside the ball of radius
$(1+d/2)B$. Since $\omega_d\le2^d$ and $(d+2)^d<2^{23}$, we obtain
\[
 T_L(B)\le (2^{23}B^d/D(L))^{10},\qquad
 \sum_{L\in\mathcal H_d}T_L(B)<2^{594}B^{10d}.
\]
For ranks $a,b\ge2$ with $a+b\le9$, dropping perpendicularity
between the spans bounds their contribution by $2^{1188}B^{10(a+b)}$.
There are at most $36$ rank pairs, giving the asserted bound since
$36\cdot2^{1188}<2^{1200}<10^{400}$. Ranks summing to less than
nine contribute only $O(B^{80})$.

For fixed $L$, let $N_L(R)$ count nonzero lattice vectors of length
at most $R$. Tiling by a bounded fundamental parallelepiped gives
$N_L(R)\sim\omega_d R^d/D(L)$ and $N_L(R)\ll_L R^d$ for all $R>0$.
By M\"obius inversion the number of lines before imposing the span
condition is $\frac12\sum_{j\ge1}\mu(j)N_L(B/j)\sim c_d B^d/D(L)$,
by dominated convergence using $\sum j^{-d}<\infty$. Repeated entries
or deficient span cost $O_L(B^{10d-1})$ tuples. Indeed, after fixing
nine entries, a repeated tenth has at most nine choices. In a deficient
tuple some entry lies in the span of the others, of dimension at most
$d-1$, with at most $(2B+1)^{d-1}$ choices by packing balls of radius
$1/2$ about the integral representatives.

Thus $T_L(B)/B^{10d}\to(c_d/D(L))^{10}$. For rank sum nine the
spans are $L,L^\perp$, and they share no real line. Summing
$T_L(B)T_{L^\perp}(B)/B^{90}$ now gives the stated limit by dominated
convergence, using the summable majorant $2^{460}D(L)^{-20}$.
Coordinate subspaces already give positive terms.
\end{proof}
\section{Selecting and counting the configurations}\label{sample}

Write $G$ for the orthogonality graph on $\mathcal A$ and
$\theta=1/45-10^{-7}$. We first deduce from Lemma~\ref{edge} that
every $A$ of size at least $\theta n$ contains at least
\begin{equation}\label{dense}
 10^{-31}\rho^2 N^{16} R^{-5}s^8
\end{equation}
ordered edges for some $R,s$ in \eqref{powers}. Indeed, for each
prefix choose a maximal $3s$-separated set of the good centers with
partners. The $3s$-balls cover all such centers. Their total volume
over prefixes exceeds $2\cdot10^{-7}V R^7$, so the number chosen
is at least $10^{-12}R^7s^{-9}$. For each chosen center use one partner.
Within a prefix the first balls of radius $1.005s$ are disjoint.
Different prefixes give disjoint vertex sets. Thus the ordered
counts add, giving \eqref{dense} since $\rho_R=\rho/R^7$.
In particular, every independent subset has size below $n/45$,
so the full set $\mathcal P$ requires at least 46 parts of smaller
diameter. We impose the bipartite exclusion only on the samples.

\paragraph{Encoding the exceptional configurations.}
Fix an ordering of the vertices. For any independent set $I$ start
with $C=\mathcal A$ and an empty record $F$. While $|C|\ge\theta n$,
choose the first vertex of maximum degree in $G[C]$. If it belongs
to $I$, record it in $F$ and remove it and its neighbors from $C$.
Otherwise just remove it. In the end $I\subseteq C\cup F$.
The record $F$ alone determines the final $C$ by repeating the same
algorithm with the membership test in $F$. On every recorded step,
at least the number in \eqref{dense} divided by $n$ vertices leave.
Since $n\le 4\rho N^9$, \eqref{powers} gives
\[
 |F|\le 16\cdot10^{31} N^2\max_{i<16}(J^{5i}s_i^{-8})
 \le 16\cdot10^{31+8\,000\,000+360\,000+7\,600\,000}
 <10^{-20}m .
\]

We count $m$-subsets of the $n$ lines. If one contains an independent
$k$-set, with $k=\lceil m/45\rceil$, it contains that set's record
$F$, say of size $j$, and at least $k-j$ other vertices from its
$C$. For each possible record the fraction containing $F$ is
$\binom mj/\binom nj$. Among these the remaining fraction with
at least this many vertices in $C$ is at most
$\exp(-4\cdot10^{-16}m)$. To see this, in the remaining $m-j$ draws
without replacement the mean success fraction is
$p=|C|/(n-j)\le1/45-9\cdot10^{-8}$.
The threshold exceeds $(m-j)p$ by at least $5\cdot10^{-8}m$.
For the success count $Y$,
\[
 \E e^{tY}\le(1+p(e^t-1))^{m-j}\qquad(t>0).
\]
Expand the product over draws and use that any $l$ prescribed draws
all succeed with probability at most $p^l$. Apply the exponential
bound at $t=10^{-8}$ using $e^t\le1+t+t^2$.
After summing over records the extra factor is at most
\[
 \sum_{j\le10^{-20}m}\binom mj\le
 (e\cdot10^{20})^{10^{-20}m}\le \exp(5\cdot10^{-19}m).
\]
The first inequality follows by weighting the binomial sum with
$(10^{-20})^j$. Hence the fraction lost to independent $k$-sets
is below $10^{-2000}$.

\paragraph{Removing the bipartite incidence locus.}
By Lemma~\ref{bipcount}, the total number of labeled copies of
$K_{10,10}$ on rational lines of height at most $N$ is at most
$10^{400}N^{90}$. A given copy occurs in at most a fraction
$(m/n)^{20}$ of the subsets under consideration. Thus the additional
fraction lost is below
\[
 10^{400}N^{90}(m/n)^{20}
 \le 10^{400+360\,000\,000-390\,000\,000}<10^{-2000}.
\]
Each surviving subset has $m!$ orderings and all are rational points
of the configuration variety. This proves the point count in
Theorem~\ref{config}.

\paragraph{Size in decimal notation.}
Write $C$ for the count in Theorem~\ref{config}. Its normalized size $C^{1/m}$ and
the size $n$ of the height set satisfy
\[
 7.27494685888868408272862
 <\frac{C^{1/m}}{10^{35\,732\,398}}
 \le\frac{n}{10^{35\,732\,398}}
 <7.27494685888868408272863 .
\]
Indeed $(1-10^{-40})n<C^{1/m}\le n$ follows from the count and
$m/n<10^{-1000}$. Before trimming, the volume and primitivity errors
in \eqref{initial} give
\[
 \left|\frac{n}{\rho N^9}-
      \frac{32\pi^4}{945}\frac{511}{512}\right|
 \le \frac{3^9}{8\cdot3000^8}+10^{-36}.
\]
For this comparison use only the grid boundary width $2M/N$
and the two common-divisor bounds above. The rational certificate
\texttt{smaller44.py} forms $J$ exactly and bounds $\pi$ by the
32- and 33-term alternating sums in
$16\arctan(1/5)-4\arctan(1/239)$. Substitution verifies the displayed
interval without computing the large coordinate algebra.

\paragraph{A deterministic selection rule.}
Order the primitive representatives lexicographically. One can take the first surviving subset.
There is also a rule using only counts of completions. List the
exceptional events indexed by records and by labeled copies above.
Given a partial decision on the vertices, count completions into
each event by binomial coefficients. The record event prescribes
$F$ and a lower bound on the number in the disjoint set $C$, and
a copy event prescribes twenty vertices. At each step keep the
feasible branch with smaller sum of event counts divided by the
number of completions, preferring exclusion in a tie. This ratio
cannot increase because the parent ratio is the weighted average of
the two branch ratios. It starts below one and is a nonnegative
integer at the end, hence vanishes. The rule is finite and has
prohibitive running time.
\section{A lower bound for examples using independence ratios}

How far could the size in Theorem~\ref{config} be reduced while
still forcing a perpendicular pair in every subset of size
$\lceil n/45\rceil$ out of $n$ lines? We give a
necessary condition valid even with weights and irrational lines.
Here $n$ may vary independently of the height sieve.

\begin{theorem}\label{size}
Let $n$ distinct lines in $\R^9$ carry nonnegative weights $w_i$
summing to one. If every perpendicular-pair-free subset has weight
strictly below $1/45$, then $n>62\,000\,000\,000\,000$.
\end{theorem}
The conclusion applies to the independence-ratio argument. A graph can still require 46 colors without satisfying its hypothesis.

\begin{proof}
Choose unit representatives $X_i$ and write $N_i$ for the lines
perpendicular to $X_i$. Pick a seven-dimensional subspace $F_i$
of $X_i^\perp$ of largest weight, and let $h_i=w(N_i\setminus F_i)$.
In eight independent draws from the weights, the probability of
obtaining a basis of $X_i^\perp$ is at least $h_i^8$. At each
step the previous successful draws span at most seven dimensions,
so at least $h_i$ weight remains available inside $X_i^\perp$
outside their span. The basis events are disjoint for distinct $i$,
since the perpendicular line of a hyperplane is unique. Therefore
\[
 \sum_i h_i^8\le1,\qquad \sum_i h_i\le n^{7/8}.
\]

Draw $G$ uniformly on $S^8$ and score each line by
$x_i=(G\cdot X_i)^2$. Keep scores above $t=3999/8000$.
Delete $i$ if $\|\operatorname{proj}_{F_i}G\|^2>x_i$.
For each surviving edge, charge the deletion of its lighter endpoint
to the endpoint $i$ with smaller \emph{score}. Ties in scores occur
with probability zero. The other endpoint $j$ lies outside $F_i$,
since otherwise $i$ would already have been deleted. The weight $w_j$ bounds the charge. If $B$ is the probability that two fixed
perpendicular lines both pass the score threshold, the event that
both pass and $i$ scores lower has probability $B/2$. Thus the expected
total charge is at most $(B/2)\sum_i h_i$.

Let $A$ be the probability of passing the score threshold and $C$ the
probability of passing and then being deleted by the subspace test.
Write $r=1-2t$. We have
\begin{align*}
 A&=1-\frac{35}{16}\sqrt t\,(1-t+3t^2/5-t^3/7),\\
 B&\le\frac{2r^{9/2}}{9\pi t},&
 C&\le\frac{7(1-t)^{5/2}r^{3/2}}{3\pi\sqrt t}.
\end{align*}
Indeed $x_i$ has density $35(1-x)^3/(32\sqrt x)$.
The joint density of two perpendicular scores is
$7(1-x-y)^{5/2}/(2\pi\sqrt{xy})$ on their simplex, by normalizing
nine independent standard Gaussians. Integrate over $x,y>t$ using
$\sqrt{xy}\ge t$ to obtain the bound on $B$.
Conditional on $x_i=x$, the one coordinate in $X_i^\perp$
missing from $F_i$ takes a fraction $U$ of the remaining squared
length with law $\mathrm{Beta}(1/2,7/2)$. Its distribution function
is at most $32\sqrt{u}/(5\pi)$. Deletion requires $t<x<1/2$
and $U<(1-2x)/(1-x)$. Multiply the distribution bound by the score density, use
$(1-x)^{5/2}/\sqrt x\le(1-t)^{5/2}/\sqrt t$ and integrate to
obtain the estimate for $C$.

Using $\pi>3.1415$ and squaring positive quantities gives
\[
 A>0.0222280834,\qquad B<8.741\cdot10^{-18},\qquad
 C<7.35\cdot10^{-7}.
\]
The resulting independent set has expected weight at least
$A-C-Bn^{7/8}/2$, which exceeds $1/45$ for
$n\le62\cdot10^{12}$. This proves the claim.
\end{proof}
\section{Consequences for coloring and partitions}
We return to general order $n$. Let $G_n$ be the orthogonality graph of $S^{n-1}$ and $G_n^{\Q}$
the graph on rational lines. These lines have rational homogeneous
coordinates. Normalized unit representatives need not have rational
entries. The fractional chromatic number of a finite graph is the minimum
total nonnegative weight on independent sets such that the sets
containing each vertex have combined weight at least one. Write
$\chi_f^{\rm fin}(G)$ for the supremum of these numbers over finite
subgraphs of $G$.

Ibiapina et al.\ \cite[Corollary 4.6 and (4.8)]{double} compute the
measurable fractional chromatic number of $G_n$ and give the
corresponding upper bound for $\chi_f^{\rm fin}(G_n)$. We obtain the
matching lower bound for $n\ge7$. The comparison of ordinary colorings
with measurable covers below is related to the transfer for Euclidean
distances of Davies \cite{D} and the comparison between Euclidean and
spherical colorings of Pokutta \cite{P}.

\begin{corollary}\label{fractional}
For $n\ge7$ we have
\[
 \chi_f^{\rm fin}(G_n^{\Q})=\chi_f^{\rm fin}(G_n)=1/\alpha_n .
\]
Also the minimum number of measurable independent sets covering
almost every point of $S^{n-1}$ equals $\chi(G_n^{\Q})=\chi(G_n)$,
where ordinary colorings have no measurability requirement.
\end{corollary}
\begin{proof}
The fractional chromatic number of a finite graph is at least its
order divided by its independence number, by summing the coverage
constraints. This gives the lower bounds by transfer. Conversely,
rotate a measurable independent set of positive measure $s$ at random
and intersect with a finite family of representatives. Give each
independent subset weight equal to its probability divided by $s$.
The total weight is $1/s$ and each vertex is covered with weight one.
Let $s$ approach $\alpha_n$.

Finitely many open caps of angular radius less than $\pi/4$ cover
the sphere by compactness, so the coloring numbers here are finite.
Suppose rational lines are colored with $k$ colors. Apply the two
weak limit passages above simultaneously to the $k$ color indicators
on the lists, with proportional vectors colored alike. Their limiting
densities $f_i$ sum to one almost everywhere, since the total measures
converge to the full probability. Thus for almost every $b$,
simultaneously for all colors,
the sets $\{h_{i,b}>0\}$ have zero internal incidence and
\[
 \sum_{i=1}^k h_{i,b}(\theta)
   =\int_{1/2}^1 s^{n-2}\,ds>0
 \quad\text{for almost every }\theta .
\]
Fix one such $b$. Taking density-one
points gives the required measurable independent sets. Conversely,
a random rotation places any finite set of directions inside such
an almost-everywhere cover with probability one. Every finite subgraph
is therefore $k$-colorable. By compactness the whole graph is
$k$-colorable, since edge conditions are closed in the product of
finite discrete color spaces and have the finite intersection property.
Finally one representative of each rational line gives an induced
subgraph of $G_n$.
\end{proof}

\subsection*{Exponential rates}
Write $\chi(\R^n)$ for the ordinary chromatic number of the graph
joining pairs at Euclidean distance one. We can now compare three
growth rates. For the finite Borsuk number, we take the square root
of the dimension as the scale in the exponent because the space of
projectors in the construction has ambient dimension quadratic in $n$.

\begin{corollary}\label{rates}
We have
\[
 \lim_{n\to\infty}\chi(G_n)^{1/n}=\sqrt2,\qquad
 \liminf_{n\to\infty}\chi(\R^n)^{1/n}\ge\sqrt2,\qquad
 \liminf_{d\to\infty}\bfins(d)^{1/\sqrt d}\ge 2^{1/\sqrt2}.
\]
\end{corollary}

For comparison, the finite constructions of Akhiiarov, Koshelev,
Kupavskii and Raigorodskii \cite{A} give the base $1.37$ for all
large dimensions in the last bound, and $1.3839$ along a subsequence.
The real projector construction gives the base
$2^{1/\sqrt2}\approx1.6325$.

\begin{proof}
For $a=1/\sqrt2+O(1/n)$, the area fraction of the double cap
$\{|x_1|>a\}$ satisfies
\[
 \frac{\int_a^1(1-s^2)^{(n-3)/2}\,ds}
      {\int_0^1(1-s^2)^{(n-3)/2}\,ds}
 =2^{-n/2+o(n)}.
\]
Indeed, bound the numerator above by its maximum integrand and
below by $n^{-1}(1-(a+1/n)^2)^{(n-3)/2}$ using the first interval
of length $1/n$. The denominator has logarithm $o(n)$ by the same
bounds starting at zero. Thus $\alpha_n=2^{-n/2+o(n)}$ by the
double-cap theorem. Corollary~\ref{fractional} gives
$\chi(G_n)\ge1/\alpha_n$.

For the matching upper bound choose a maximal set of points on the
sphere with chordal distances at least $1/(2n)$. Disjoint open balls
of radius $1/(4n)$ around them lie in the ball of radius $1+1/(4n)$.
Comparing volumes bounds the number $M$ of points by $(1+4n)^n$.
By maximality and the relation between arc and chord, every point of
the sphere lies within angle $1/n$ of one of the chosen points.

A uniformly centered double cap of angular radius $\pi/4-2/n$ hits
any fixed point with probability $s_n=2^{-n/2+o(n)}$ by the integral
estimate above. With $\ell=\lceil(1+\log M)/s_n\rceil$ independent
choices, the expected number of missed points in the net is
$M(1-s_n)^\ell\le M e^{-\ell s_n}<1$. Fix a choice covering the net.
Enlarging each cap by $1/n$ covers the sphere and still excludes
perpendicular pairs within each double cap. This gives a coloring
with at most $\ell=2^{n/2+o(n)}$ colors.

Scaling the sphere by $1/\sqrt2$ takes perpendicular pairs to unit
distances, so $\chi(\R^n)\ge\chi(G_n)$. The Euclidean lower bound
also follows from Davies \cite{D} and the double-cap theorem by
restricting a measurable coloring to a generic translate of this
scaled sphere, using Fubini.

Finally, set $d_n=n(n+1)/2-1$. For each $V\in\mathcal V_n$ with a
perpendicular pair, the projector images require at least $|V|/i(V)$
pieces by the projector distance formula in Section~\ref{sec:transfer}. Taking the supremum gives
$\bfins(d_n)\ge1/\alpha_n$. For general large $d$, choose the
largest $n$ with $d_n\le d$. Embed the configuration isometrically in
$\R^d$ and use $n/\sqrt d\to\sqrt2$ to obtain
\[
 \frac{\log_2\bfins(d)}{\sqrt d}
       \ge\frac{n/2+o(n)}{\sqrt d}
       =\frac1{\sqrt2}+o(1).
\]
\end{proof}

\section*{Scope of the formal verification}
Lean~4.35.0 has checked formal proofs of all fifteen numbered results,
including the equality case in Theorem~\ref{thm:rank-one-cap}.
The \href{https://github.com/sashakolpakov/borsuk-finite/blob/0f9ddc1810f541b562eb2f837feb0f710895ee4f/verification/Hexagon.md}{statement index at revision \texttt{0f9ddc1}}
links each result to its Lean declarations and gives the commands
for reproducing the checks. The statements and numbering are unchanged
from version~2.

For Theorem~\ref{config},
\href{https://github.com/sashakolpakov/borsuk-finite/blob/0f9ddc1810f541b562eb2f837feb0f710895ee4f/verification/FiniteBorsuk/HeightConclusions.lean#L42-L54}{\texttt{Height.theorem\_one}}
proves the strict count for the specified sieve. The proof derives the
estimate on perpendicular pairs from the sixteen truncations and the
local count in Lemma~\ref{edge}. It also proves the bounds on the
exceptional samples, including those containing a $K_{10,10}$.
The \href{https://github.com/sashakolpakov/borsuk-finite/blob/0f9ddc1810f541b562eb2f837feb0f710895ee4f/verification/TheoremOneAudit.lean}{statement and axiom check}
spells out the Euclidean conclusion of \texttt{finite\_dim\_44\_exact}.
The deterministic selection rule defines a particular list of
$10^{16\,000\,000}$ rational points in dimension $44$. Lean proves its
properties without enumerating the list.

The formal proofs sometimes use different arguments. For example,
the sampling estimate in Section~\ref{sample} uses factorial moments
in Lean. The proof of Theorem~\ref{main} uses an adaptation of the
LeanShadow proof of the real cap bound~\cite{double}.
The \href{https://github.com/sashakolpakov/borsuk-finite/actions/runs/52849196880}{automated checks}
verify that the proofs use no axioms beyond propositional extensionality,
classical choice and quotient soundness.

\paragraph{Versions and contributions.}
Version~2 extended the real transfer paper \cite{first} by adding
the point count, size bounds and the analysis of bipartite incidences.
Version~3 records the completed formalization.
Alexander Kolpakov directed the investigation. OpenAI Codex assisted
with proof discovery, checking, formalization and drafting.
The \href{https://github.com/sashakolpakov/borsuk-finite}{companion repository}
separates manuscripts, research notes and verification code.

\clearpage
\appendix
\section{The projective cap bound}\label{sec:cap-proof}

We include the rank-one case of the shadow argument of Nowicki and
Eve \cite[Theorem 10 and Corollary 12, pp.~17--21]{shadow}, adapted
to two families of lines by taking the orthogonal complement in the
second variable. Their proof builds on the projective variations
of Ibiapina, Gomes, Pio, Belo and Ferreira \cite{double}.
In rank one the compactness needed in this argument follows from
an explicit two-step kernel. We give the details to isolate the
geometric input from the higher-rank results.

Let $\mathbb F=\mathbb R,\mathbb C$ or $\mathbb H$ have real
dimension $m$, and let $n\ge3$. On the right lines in $\mathbb F^n$
let $\sigma$ be the invariant probability induced by the unit sphere.
Write $x$ for a unit representative of the line $[x]$, $x^*$ for
conjugate transpose, and $P_x=xx^*$. For a fixed unit vector $e$,
the random variable $r=|e^*x|^2$ has density
\[
 f(r)=c\,r^{m/2-1}(1-r)^{m(n-1)/2-1},\qquad 0<r<1,
 \qquad B(s)=\int_s^1 f(r)\,dr .
\]
Indeed one may take $e$ to be the first coordinate vector and
normalize a vector of independent real standard Gaussians. The
first $m$ squares and the remaining $m(n-1)$ squares have independent
gamma sums with the same scale, giving the stated beta density.
Define
\[
 h(a)=1-B(1-B^{-1}(a)),\qquad 0\le a\le1 .
\]
This is a continuous increasing function with endpoints zero and
one, smooth with positive derivative on the open interval.

\begin{theorem}[Rank-one cap bound]\label{thm:rank-one-cap}
Let $A,D$ be measurable families of lines. Suppose a uniform
orthogonal pair lies in $A\times D$ with probability zero. Then
\[
 h(\sigma(A))+\sigma(D)\le1 .
\]
In particular, a measurable family containing no orthogonal pair
has probability at most $B(1/2)$. Equality in this last bound
forces agreement up to a null set with an open cap
$\{[x]: |e^*x|^2>1/2\}$.
\end{theorem}

\begin{proof}
A uniform orthogonal pair is sampled by choosing the first line
uniformly, then the second uniformly inside its perpendicular space.
Its law is symmetric by invariance. Let $R$ be the self-adjoint
averaging operator on $L^2(\sigma)$ defined by this second choice.

\paragraph{Existence of maximizing pairs.}
The operator $R$ is compact. In two steps from $[x]$, choose
$[y]\perp[x]$ and then $[z]\perp[y]$. Since $x\in y^\perp$,
$|x^*z|^2$ has the beta law with parameters $m/2,m(n-2)/2$.
The stabilizer of $[x]$ is transitive on each level of this
quantity, as follows by choosing the phase of $z$ and rotating
its component in $x^\perp$. Comparing with the density $f$ shows
that $R^2$ has kernel
\[
 c'\bigl(1-|x^*z|^2\bigr)^{-m/2}
\]
relative to $\sigma$. Its truncations are bounded kernels, hence
compact operators. The discarded nonnegative symmetric kernel has
constant row integral tending to zero by integrability, so its
operator norm tends to zero by Cauchy--Schwarz. Thus $R^2$ is
compact and so is $R$, since
$\|Rg\|_2^2=\langle g,R^2g\rangle$.

For any continuous increasing $H:[0,1]\to[0,1]$ with endpoints
zero and one, maximize $H(\sigma(A))+\sigma(D)$ under the stated
zero-incidence constraint. Allow functions $0\le u,v\le1$ in place
of indicators, with $\langle u,Rv\rangle=0$ and with the two
integrals as arguments of the objective. This relaxation attains
its maximum by weak compactness in $L^2$ and compactness of $R$,
which preserves the constraint under simultaneous weak limits.
The sets $\{u>0\}$ and $\{v>0\}$ still have zero incidence because
the integrand on orthogonal pairs is nonnegative, and their masses
can only increase. Thus a maximizing pair of sets exists.

\paragraph{Matrix derivatives.}
Use the real inner product $\langle U,V\rangle=\operatorname{Re}
\operatorname{tr}(UV)$ on the space $\mathcal S$ of traceless
Hermitian matrices. Hermitian matrices diagonalize in an orthonormal
basis over each field. Indeed, as real self-adjoint maps their
eigenspaces are invariant under right scalar multiplication, and
one can take orthonormal bases over $\mathbb F$ in those eigenspaces.
For a measurable family $A$ put
\[
 F_A(Z)=\sigma(e^Z A)=\int_A\|e^Zx\|^{-mn}\,d\sigma([x]),
 \qquad Z\in\mathcal S .
\]
Here $e^Z$ acts on lines. To get the identity, take the cone of $A$
inside the unit ball after applying $e^Z$, pull it back and integrate
in polar coordinates. The real determinant of $e^Z$ is one.
This formula is real analytic in $Z$, since the squared norm is
positive uniformly in $x$ near any fixed real $Z$ and the power
series for the negative power converges locally uniformly.

Write $G_A,Q_A$ for the gradient and Hessian of $F_A$ at zero.
Differentiating gives
\[
 \begin{split}
 g_x&=m(I-nP_x),\qquad G_A=\int_A g_x\,d\sigma,\\
 Q_A[T,T]&=\int_A\left(\langle g_x,T\rangle^2
    -2mn\|(I-P_x)Tx\|^2\right)d\sigma .
 \end{split}
\]
Indeed $\|e^{tT}x\|^2=x^*e^{2tT}x$, and the second derivative
of its logarithm at zero is $4(\|Tx\|^2-(x^*Tx)^2)$.

Identify symmetric bilinear forms on $\mathcal S$ with symmetric
tensors via the inner product. Let $\Psi$ be the linear map from
these tensors to Hermitian matrices specified by
$\Psi(T\otimes T)=T^2$, using the symmetrized product
$(TU+UT)/2$ for mixed terms. It takes positive semidefinite
forms to positive semidefinite matrices by spectral decomposition.
We have
\begin{equation}\label{eq:cap-contraction}
 \Psi(Q_A)=-\frac{m(n-2)}2\,G_A .
\end{equation}
Indeed, take $x$ to be the first basis vector. An orthonormal basis
of the Hermitian off-diagonal block touching its row and column
consists of matrices with one entry $\gamma/\sqrt2$ below the
first diagonal entry and its conjugate in the transposed position,
where $\gamma$ ranges over the standard real basis of $\mathbb F$.
The sum of the squares of these matrices is
$m(I+(n-2)P_x)/2$. The negative term of the Hessian integrand
is $-mn$ times the squared norm of the projection onto this block.
Subtracting $mn$ times that sum from $g_x^2$ gives
$-m(n-2)g_x/2$ as claimed.

\paragraph{Variations and the zero-gradient case.}
Suppose a maximizing pair has masses $a=\sigma(A)$ and $b=\sigma(D)$
strictly between zero and one, with $H$ smooth near $a$ and
$H'(a)>0$. The pair $(e^ZA,e^{-Z}D)$ still has zero incidence.
The action is a smooth diffeomorphism of the manifold of ordered
orthogonal lines, which preserves null sets for its smooth invariant
measure. Equivalently, in local charts one may first choose a line
and then a line in its orthogonal complement using smooth local
orthonormal frames. The law has smooth positive density there.
Maximality at zero gives
\[
 G_D=H'(a)G_A,\qquad
 H''(a)G_A^2-m(n-2)H'(a)G_A\preceq0 ,
\]
by applying \eqref{eq:cap-contraction} to the nonpositive Hessian of
$H(F_A(Z))+F_D(-Z)$.

We show $G_A\ne0$. Otherwise let $j\ge2$ be the first nonconstant
Taylor degree of $F_A$ at zero. Such a degree exists. At a density
point $[e]$ of $A$, contract the line of $e$ by $\epsilon$ and fix
$e^\perp$, then multiply the map by a positive scalar to make
its real determinant one. This gives a map $e^Z$ whose inverse
acts as $w\mapsto\epsilon w$ in the chart $[e+w]$, $w\perp e$,
of full measure. Thus $F_A(Z)$ tends to one. Indeed, on each bounded
set in the chart the smooth density is bounded, and the fraction
missing $A$ after contraction tends to zero by the density-point
property. The probability of the complement of large bounded sets
is arbitrarily small. Hence $F_A$ is nonconstant.

Put
\[
 U(Z)=H'(a)(F_A(Z)-a)+F_D(-Z)-b .
\]
Taylor expansion of $H$ and maximality give $U(Z)\le O(\|Z\|^{2j})$.
The average of $U$ over each unitary conjugacy orbit of $Z$ is
zero. In fact, averaging $\|e^Zx\|^{-mn}$ over uniform $[x]$
gives one by the volume formula, and likewise for $-Z$.
Consequently every Taylor term of $U$ of degree below $2j$ vanishes.
Otherwise the first nonzero such homogeneous term is nonpositive
everywhere by the displayed upper bound and has zero average on
each orbit, a contradiction.

For small $Y,Z$ set
\[
 T(Y,Z)=\tfrac12\log(e^Ze^{2Y}e^Z).
\]
This is analytic and traceless Hermitian by positivity and real
determinant one. Polar decomposition writes $e^Ye^Z=K e^{T(Y,Z)}$
with $K$ unitary. Its inverse adjoint is $e^{-Y}e^{-Z}=K e^{-T(Y,Z)}$.
Thus, writing $A_Z=e^Z A$, $D_Z=e^{-Z}D$, we have
\[
 U(T(Y,Z))=H'(a)(F_{A_Z}(Y)-a)+F_{D_Z}(-Y)-b .
\]
At $Y=0$ its first and second $Y$ derivatives are respectively
$O(\|Z\|^{2j-1})$ and $O(\|Z\|^{2j-2})$, since $T(0,Z)=Z$.
Taking the gradient and applying \eqref{eq:cap-contraction} to the
Hessian gives
\[
 H'(a)G_{A_Z}-G_{D_Z}=O(\|Z\|^{2j-1}),\qquad
 H'(a)G_{A_Z}+G_{D_Z}=O(\|Z\|^{2j-2}).
\]
It follows that $G_{A_Z}=O(\|Z\|^{2j-2})$. The $Y$ derivative of
$T$ at $(0,Z)$ is invertible with bounded inverse near $Z=0$
because it is the identity at the origin. Since
$F_{A_Z}(Y)=F_A(T(Y,Z))$, this gives
$\nabla F_A(Z)=O(\|Z\|^{2j-2})$, contradicting the nonzero
Taylor term of degree $j-1$ in this gradient.

\paragraph{Comparison with the beta tail.}
The nonzero traceless matrix $G_A$ has a negative eigenvalue
$-\gamma$, with unit eigenvector $e$. Put $s=B^{-1}(a)$.
The integral of $m(nr-1)$, where $r=|e^*x|^2$, over a set of
mass $a$ is largest on the upper tail. Hence
\[
 \gamma=\int_A m(nr-1)\,d\sigma
 \le\int_s^1 m(nr-1)f(r)\,dr
 =2s(1-s)f(s)=:\gamma_* .
\]
The last identity follows by differentiation, and equality forces
the upper tail up to null sets since the law has no atoms.
The second variation on $e$ now gives
\[
 \frac{H''(a)}{H'(a)}
 \le-\frac{m(n-2)}{\gamma}
 \le-\frac{m(n-2)}{\gamma_*}
 =\frac{h''(a)}{h'(a)} .
\]
For the last identity use
$h'(a)=f(1-s)/f(s)=(s/(1-s))^{m(n-2)/2}$.

If the asserted inequality failed, let
\[
 H_\epsilon(x)=
 \frac{\int_0^x e^{\epsilon t}h'(t)\,dt}
      {\int_0^1 e^{\epsilon t}h'(t)\,dt}.
\]
For small $\epsilon>0$ the violation persists by uniform convergence
to $h$. The maximum then exceeds one, hence has both masses in
$(0,1)$ by the uniform marginals. Yet
$H_\epsilon''/H_\epsilon'=h''/h'+\epsilon$ contradicts the preceding
comparison. This proves the inequality. For $D=A$ it becomes
$B(s)\le B(1-s)$, or $s\ge1/2$. At equality the pair is a maximizing
pair with $H=h$, and equality throughout the comparison forces
agreement with a cap as claimed.
\end{proof}

\end{document}